\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cP}{\mathsf{P}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\coNP}{\mathsf{coNP}}
\newcommand{\opp}[1]{\overline{#1}}
\DeclareMathOperator{\Aut}{Aut}

\DeclareMathOperator{\Lk}{Lk}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Axis}{Axis}
\DeclareMathOperator{\red}{red}

\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\ab}{ab}
\DeclareMathOperator{\LCP}{LCP}
\DeclareMathOperator*{\bigast}{\text{\Large $\ast$}}

\begin{document}

\title[Compressed primitivity in fixed rank]{Compressed primitivity in a free group of fixed rank}
\author{Fereydoun Memarzanjany}
\date{1 January 2027}

\begin{abstract}
Let $F_r$ be a free group of fixed finite rank $r$. Given a binary straight-line program representing an element $w\in F_r$, we prove that deciding whether $w$ belongs to some free basis of $F_r$ lies in deterministic polynomial bit time. The identity element is never primitive and is rejected. When $w$ is primitive, the algorithm constructs straight-line programs of polynomial bit size for an ordered free basis of $F_r$ beginning with $w$. More generally, for an arbitrary finite list of straight-line programs in $F_r$, we compute in deterministic polynomial bit time the unique carrying free factor system refining every carrying system, an ambient free basis partitioned into those factors and a complement, and conjugators placing each nonidentity input into its assigned factor. We also compute least based free factors, test and complete ordered partial bases, and decide constrained simultaneous subgroup placements.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $F_r = F(x_1,\dots,x_r)$ denote the free group of finite rank $r \ge 0$ on a fixed ordered basis $(x_1,\dots,x_r)$, with signed generator alphabet
\[
\Sigma_r = \{x_1, x_1^{-1}, \dots, x_r, x_r^{-1}\}.
\]
An element $g \in F_r$ is \emph{primitive} if it belongs to some free basis of $F_r$, or, when $r\ge1$, equivalently if $g = \varphi(x_1)$ for some automorphism $\varphi \in \Aut(F_r)$. In particular, no free basis contains the identity element $1 \in F_r$, so $1$ is never primitive in any rank $r \ge 0$ (and $F_0 = \{1\}$ has no primitive elements). For explicit inputs, see Whitehead's two papers~\cite{WhiteheadCut,Whitehead1936} on reduction and equivalence, Gersten~\cite{Gersten1984} on the subgroup problem, and Stallings~\cite{Stallings1983,Stallings1999} on folding and handlebodies. For polynomial-time minimization, free-factor and primitivity tests in the ordinary length model, see Roig, Ventura, and Weil~\cite[Theorem~3.4 and Corollaries~3.9--3.12]{RoigVenturaWeil2007}. For free-product decompositions see Dicks~\cite[Sections~4--5]{Dicks2017}.

Products of automorphisms can generate long words even on one letter. Compressed algorithms for such words and for subgroup problems~\cite{Lohrey2006,Schleimer2008,Lohrey2014,Linton2023} use \emph{straight-line programs} (SLPs): acyclic context-free grammars generating a single word whose expanded length $N$ can be exponential in the bit size $s$ of the grammar. Even in rank two, the elementary primitive family $w_m = x_1^{2^m} x_2$ is generated by $m + O(1)$ binary concatenations, whereas performing one unit Nielsen shear $x_2 \mapsto x_1^{-1} x_2$ at a time requires $2^m$ operations.

Kapovich~\cite[pp.~2--3]{Kapovich2026} initiated a systematic complexity study of compressed orbit and primitivity questions in $F_r$ when the ambient rank $r$ is fixed. Using compressed Stallings folding and subgroup membership due to Linton~\cite[Theorems~5.7--5.8 and Corollary~5.9]{Linton2023}, Kapovich proved that for every fixed $r \ge 2$, the compressed primitivity problem in $F_r$ belongs to $\NP$~\cite[Theorem~1.1]{Kapovich2026}, that compressed automorphic minimality recognition lies in $\cP$~\cite[Theorem~6.5]{Kapovich2026}, and that for $r = 2$ compressed primitivity lies in $\cP$~\cite[Theorem~1.2]{Kapovich2026}. Whether compressed primitivity in fixed rank $r \ge 3$ admits a deterministic polynomial-time algorithm---or even lies in $\coNP$, and hence in $\NP \cap \coNP$---was posed as Open Problem~1.3 of~\cite{Kapovich2026}.

The purpose of this paper is to give an affirmative deterministic polynomial-time answer to Kapovich's Open Problem~1.3 for every fixed rank $r \ge 3$ (also treating $r \in \{0,1,2\}$), and to construct compressed certificates for the least carrying free factor, a free-factor complement, basis completion of primitive elements and partial bases, finest carrying free factor systems for arbitrary finite lists of conjugacy classes, and constrained simultaneous subgroup placements.

\subsection*{Encoding and conventions}
Throughout the paper, for any finite alphabet $\Sigma$ equipped with a fixed-point-free involution $a \mapsto \opp{a}$ (on $\Sigma_r$, $\opp{x_i} = x_i^{-1}$ and $\opp{x_i^{-1}} = x_i$), we extend inversion to formal strings $u = a_1 \cdots a_m \in \Sigma^*$ by reversing order as well as sign, $\opp{u} = \opp{a_m} \cdots \opp{a_1}$. We write $\red(u) \in \Sigma_r^*$ for the unique freely reduced word representing the same element as $u$ in $F_r$, and $\ev(u) \in F_r$ for that group element. Complexity is measured in deterministic bit operations on a standard multitape Turing machine as a function of the binary encoded length of the input, with the ambient rank $r$ treated as a fixed constant unless stated otherwise.

\begin{definition}[Shared binary straight-line programs]\label{def:slp}
Let $\Sigma$ be a finite alphabet. A \emph{shared binary straight-line program} over $\Sigma$ is a pair
\[
\mathcal{G} = \bigl((R_1,\dots,R_m),\ (o_1,\dots,o_t)\bigr)
\]
with $m, t \in \N$, where each production $R_i$ ($1 \le i \le m$) defines a nonterminal $A_i$ whose right-hand side is either the empty word $\varepsilon$, a single terminal letter $a \in \Sigma$, or a binary concatenation $A_j A_k$ of strictly earlier nonterminals $1 \le j, k < i$, and each output root $o_\ell$ ($1 \le \ell \le t$) is either $\varepsilon$, a letter $a \in \Sigma$, or a reference $A_j$ ($1 \le j \le m$). Encode $m+1,t+1$ by their positive binary strings, each preceded by its length in unary with a zero delimiter. Use fixed tags distinguishing cases, binary indices and zero padding to two slots of $\lceil\log_2(i+1)\rceil$ bits per rule $i$ and one slot of $\lceil\log_2(m+2)\rceil$ bits per root. Terminal payloads have fixed width for fixed $\Sigma$. Check ranges, all required padding and the exact end of input. Scan only records actually present, comparing their counts with the headers. For a listed alphabet also count its explicit description and the bits for letter indices. For fixed $\Sigma$, the \emph{bit size} $\|\mathcal{G}\|$ of $\mathcal{G}$ satisfies
\[
\|\mathcal{G}\| \asymp 1 + \sum_{i=1}^m \bigl(1 + \lfloor \log_2(i+1)\rfloor\bigr) + \sum_{\ell=1}^t \bigl(1 + \lfloor \log_2(m+2)\rfloor\bigr).
\]
Each symbol or root $X$ expands inductively to a literal word $W_{\mathcal{G}}(X) \in \Sigma^*$ of length $|W_{\mathcal{G}}(X)| \le 2^m \le 2^{\|\mathcal{G}\|}$; when $\Sigma = \Sigma_r$, we write $\ev_{\mathcal{G}}(X) = \ev(W_{\mathcal{G}}(X)) \in F_r$. A single-output binary SLP is the case $t = 1$.
\end{definition}

Kapovich~\cite[Definitions~2.1--2.2 and Proposition~2.3]{Kapovich2026} encodes a single-output straight-line program over $\Sigma_r$ by allowing productions $A_i \to U_i$ ($1 \le i \le m$) whose right-hand sides $U_i \in (\Sigma_r \cup \{A_1,\dots,A_{i-1}\})^*$ have arbitrary finite length (including empty right-hand sides, unit aliases, and unused rules), serialized over a fixed $9+2r$-symbol alphabet with binary production headers and references. In Proposition~\ref{prop:kapovich-encoding} we verify that syntactic validity testing of arbitrary bit strings and bidirectional conversion between Kapovich's canonical grammar encoding and Definition~\ref{def:slp} take deterministic polynomial bit time, so deterministic polynomial bit complexity is identical across both representations.

\begin{definition}[Free factors and free factor systems]\label{def:factor-system}
Let $F_r$ be the free group of rank $r \ge 0$.
\begin{enumerate}
\item A subgroup $A \le F_r$ is a \emph{free factor} of $F_r$ if there exists a subgroup $B \le F_r$ such that the multiplication map $A * B \to F_r$ is an isomorphism; any such $B$ is a \emph{complement} to $A$. For a subset $S \subseteq F_r$, a free factor $A$ of $F_r$ is the \emph{least based free factor} containing $S$ if $S \subseteq A$ and $A \subseteq H$ for every free factor $H$ of $F_r$ satisfying $S \subseteq H$.
\item A \emph{free factor system} of $F_r$ is a finite set $\mathcal{A} = \{[A_1],\dots,[A_s]\}$ ($s \ge 0$) of conjugacy classes of nontrivial subgroups $A_1,\dots,A_s \le F_r$ arising from a single free product decomposition $F_r = A_1 * \cdots * A_s * B$, where the complementary free factor $B$ may be trivial or nontrivial.
\item A free factor system $\mathcal{A} = \{[A_1],\dots,[A_s]\}$ \emph{carries} a family of elements (or conjugacy classes) $\{w_\ell\}_{\ell=1}^t$ in $F_r$ if for every $\ell$ with $w_\ell \ne 1$ there exist $a \in \{1,\dots,s\}$ and $g_\ell \in F_r$ such that $g_\ell^{-1} w_\ell g_\ell \in A_a$. A system $\mathcal{A}$ \emph{refines} another system $\mathcal{A}' = \{[A'_1],\dots,[A'_{s'}]\}$ if for every $a \in \{1,\dots,s\}$ there exist $a' \in \{1,\dots,s'\}$ and $g \in F_r$ such that $g^{-1} A_a g \subseteq A'_{a'}$.
\end{enumerate}
\end{definition}

Note that when all $w_\ell = 1$ in $F_r$, the empty free factor system $\mathcal{A} = \varnothing$ (with $s = 0$ and $B = F_r$) carries $\{w_\ell\}$ and refines every free factor system.

\subsection*{Main results}

\begin{theorem}[Compressed primitivity, least factor, and completion]\label{thm:main}
Fix an integer $r \ge 0$. There is a deterministic algorithm running in time polynomial in the input bit size $\|\mathcal{G}\|$ (with malformed encodings rejected in polynomial bit time) that, given a binary straight-line program $\mathcal{G}$ representing an element $w = \ev_{\mathcal{G}}(o_1) \in F_r$, computes:
\begin{enumerate}
\item an integer $q \in \{0,1,\dots,r\}$ and a shared binary straight-line program $\mathcal{B}$ of bit size polynomial in $\|\mathcal{G}\|$ with $r$ outputs $(b_1,\dots,b_r)$ forming an ordered free basis of $F_r$ such that $A = \langle \ev_{\mathcal{B}}(b_1),\dots,\ev_{\mathcal{B}}(b_q)\rangle$ is the unique least based free factor of $F_r$ containing $w$ (with $q = 0$ and $A = \{1\}$ if and only if $w = 1$), while $B = \langle \ev_{\mathcal{B}}(b_{q+1}),\dots,\ev_{\mathcal{B}}(b_r)\rangle$ is a free-factor complement to $A$; and
\item the Boolean decision of whether $w$ is primitive in $F_r$, where $w$ is rejected when $q \ne 1$ and, when $q = 1$, $w$ is primitive if and only if $w = \ev_{\mathcal{B}}(b_1)^{\pm 1}$; whenever $w$ is primitive, $\mathcal{B}$ satisfies $W_{\mathcal{B}}(b_1) = \red(W_{\mathcal{G}}(o_1))$ and thus $\ev_{\mathcal{B}}(b_1) = w$.
\end{enumerate}
In particular, for every fixed rank $r \ge 3$, the compressed primitivity problem in $F_r$ belongs to $\cP$, answering Open Problem~1.3 of Kapovich~\cite{Kapovich2026} in the affirmative.
\end{theorem}

The underlying graph reduction handles an arbitrary finite number of input words simultaneously, without fixing the length of the list.

\begin{theorem}[Unbounded lists, free factor systems, and partial bases]\label{thm:many}
Fix an integer $r \ge 0$. There are deterministic algorithms running in time polynomial in the total input bit size $\|\mathcal{G}\|$ (with no bound on the number $t$ of roots) for each of the following tasks on a shared binary straight-line program $\mathcal{G}$ with $t \ge 0$ outputs representing $w_1,\dots,w_t \in F_r$:
\begin{enumerate}
\item \emph{Finest carrying free factor system:} compute integers $s \in \{0,\dots,r\}$ and $q_1,\dots,q_s \ge 1$ with $\sum_{a=1}^s q_a \le r$, together with a shared binary SLP of polynomial bit size encoding an ordered ambient free basis of $F_r$ partitioned into blocks $B_1,\dots,B_s, B_{\mathrm{comp}}$ of cardinalities $q_1,\dots,q_s, r - \sum_{a=1}^s q_a$, an assignment $\ell \mapsto a(\ell) \in \{1,\dots,s\}$ for every $\ell$ with $w_\ell \ne 1$, and SLP words $g_\ell, z_\ell$ such that $A_a = \langle B_a\rangle$ satisfies
\[
g_\ell^{-1} w_\ell g_\ell = z_\ell \in A_{a(\ell)} \qquad (w_\ell \ne 1),
\]
and $\mathcal{A} = \{[A_1],\dots,[A_s]\}$ is a carrying free factor system for $\{w_1,\dots,w_t\}$ that refines every carrying free factor system (unique up to reordering and individual conjugation of its factors).
\item \emph{Least based free factor of a list:} compute $p \in \{0,\dots,r\}$ and a shared binary SLP of polynomial bit size for an ordered free basis $(a_1,\dots,a_r)$ of $F_r$ such that $\langle a_1,\dots,a_p\rangle$ is the unique least based free factor of $F_r$ containing $\{w_1,\dots,w_t\}$ literally, with complement $\langle a_{p+1},\dots,a_r\rangle$.
\item \emph{Ordered partial basis recognition and completion:} decide whether the ordered tuple $(w_1,\dots,w_t)$ extends to an ordered free basis of $F_r$, and on positive instances (which necessarily satisfy $0 \le t \le r$) output a shared binary SLP of polynomial bit size for an ordered free basis $(b_1,\dots,b_r)$ of $F_r$ whose first $t$ entries have literal freely reduced expansions $\red(W_{\mathcal{G}}(o_1)),\dots,\red(W_{\mathcal{G}}(o_t))$.
\end{enumerate}
\end{theorem}

Combining parts~(1) and~(2) of Theorem~\ref{thm:many} yields a polynomial-time decision procedure for placing arbitrarily many finitely generated compressed subgroups simultaneously into free factors of prescribed capacities.

\begin{corollary}[Constrained simultaneous subgroup placement]\label{cor:packets}
Fix an integer $r \ge 0$. Suppose we are given a shared binary straight-line program encoding finite generating lists for $m \ge 0$ subgroups $H_1,\dots,H_m \le F_r$ (with $m$ and the generator counts unrestricted), positive integers $r_1,\dots,r_d \ge 1$ ($d \ge 0$), a permitted destination set $P_i \subseteq \{1,\dots,d\}$ for each $i \in \{1,\dots,m\}$, and two explicitly listed relations $E_{\mathrm{same}}, E_{\mathrm{diff}} \subseteq \{1,\dots,m\}^2$ restricted to pairs $(i,i')$ for which both $H_i$ and $H_{i'}$ are nontrivial. One can decide in deterministic polynomial bit time whether there exist a free product decomposition
\[
F_r = F_{(1)} * \cdots * F_{(d)} * B_{\mathrm{comp}} \qquad \bigl(\rk(F_{(j)}) = r_j\bigr),
\]
a destination map $\sigma \colon \{1,\dots,m\} \to \{1,\dots,d\}$ with $\sigma(i) \in P_i$ for all $i$, $\sigma(i) = \sigma(i')$ for all $(i,i') \in E_{\mathrm{same}}$, and $\sigma(i) \ne \sigma(i')$ for all $(i,i') \in E_{\mathrm{diff}}$, and elements $g_1,\dots,g_m \in F_r$ satisfying $g_i^{-1} H_i g_i \subseteq F_{(\sigma(i))}$ for every $i$. On positive instances, the algorithm outputs a shared binary SLP of polynomial bit size for the partitioned ambient basis of $F_{(1)},\dots,F_{(d)}, B_{\mathrm{comp}}$, the map $\sigma$, and the conjugators $g_1,\dots,g_m$. All lists, including empty generating and destination lists, have individual delimiters, and all integers have standard binary encodings. Time includes the full length of these data.
\end{corollary}

\begin{remark}[Simultaneous conjugacy into a single basis]\label{rem:concat-basis}
Corollary~\ref{cor:packets} immediately decides whether $m$ ordered compressed tuples $T_1,\dots,T_m$ in $F_r$ can be individually conjugated by $g_1,\dots,g_m \in F_r$ so that the concatenation of the conjugated tuples $(g_1^{-1} T_1 g_1,\dots,g_m^{-1} T_m g_m)$ extends to an ordered free basis of $F_r$: discard any empty tuples $T_i = ()$, require each remaining tuple $T_i$ of length $k_i \ge 1$ to pass the ordered partial-basis test of Theorem~\ref{thm:many}(3), and invoke Corollary~\ref{cor:packets} with one dedicated destination of rank $k_i$ for each nonempty $T_i$. Because a free factor of rank $k_i$ contained in another free factor of equal rank $k_i$ coincides with it, each conjugated tuple $g_i^{-1} T_i g_i$ is then a free basis of its assigned destination factor $F_{(i)}$. Note also that restricting $E_{\mathrm{diff}}$ in Corollary~\ref{cor:packets} to nontrivial subgroups is essential: allowing arbitrary pairwise disequality constraints $\sigma(i) \ne \sigma(i')$ among $m$ trivial subgroups $H_i = \{1\}$ for $d = 3$ would encode graph $3$-coloring on $m$ vertices.
\end{remark}

\subsection*{Relation to prior work and scope boundaries}

We record how Theorems~\ref{thm:main} and~\ref{thm:many} relate to earlier compressed and uncompressed free-group algorithms, and state explicitly what is not claimed.

\begin{enumerate}
\item \emph{Kapovich's $\NP$ certificate and rank-two algorithm.} In~\cite[Theorems~1.1 and~4.3, Section~5]{Kapovich2026}, a nonempty cyclically reduced word using $s$ basis letters leads to $s-1$ guessed pairs of cycle positions. Equality with the group on the used letters is checked by compressed membership~\cite[Corollary~5.9]{Linton2023}. In rank two the deterministic method~\cite[Theorem~1.2]{Kapovich2026} exploits abelianization and the classification of primitive conjugacy classes. For every fixed rank at least two, the minimality test~\cite[Theorem~6.5]{Kapovich2026} takes an arbitrary input and decides whether its cyclic length can be decreased by an automorphism. Our construction decides primitivity directly by a sequence of graph operations.
\item \emph{Distinction from compressed Whitehead minimization (Open Problem~1.4).} Kapovich's Open Problem~1.4~\cite[p.~3]{Kapovich2026} asks about the complexity of compressed Whitehead minimization in fixed rank $r\ge2$. One would like to produce a compressed shortest representative. Section~\ref{sec:checks} distinguishes a separate rank-two project. We leave that minimization problem in higher ranks aside. Our algorithm resolves Open Problem~1.3 without solving Open Problem~1.4 because splitting a heavily used graph edge into two copies and resetting circuit grammars via basis inversion transforms the ambient carrier graph to expose free-factor splittings rather than descending monotonically in cyclic word length with respect to a fixed ambient basis.
\item \emph{Uncompressed Whitehead and free-factor algorithms.} For uncompressed inputs of length $N$, polynomial-time bounds were proved by Roig, Ventura, and Weil~\cite[Section~3]{RoigVenturaWeil2007}; qualitative cut-vertex characterizations of free-product factorizations and immediate cancellation properties for primitive words were analyzed by Whitehead~\cite{WhiteheadCut,Whitehead1936}, Stallings~\cite{Stallings1999}, Manning~\cite[Section~3]{Manning2010}, Cashen and Macura~\cite[Section~4, especially Lemma~4.4]{CashenMacura2011}, Dicks~\cite[Sections~4.6 and~5.2]{Dicks2017}, and Ascari~\cite[Theorem~B]{Ascari2021}. Lemma~\ref{lem:stop} gives a self-contained universal-cover splicing proof of the no-cut-vertex stopping criterion on general finite graphs (allowing bridges, loops, and multiple edges).
\item \emph{Compressed automata, recompression, and Stallings folding with generator words.} Deterministic polynomial-time equality, free and cyclic reduction, composition-system conversion, and fully compressed pattern matching are due to Plandowski~\cite{Plandowski1994}, Hagenah~\cite{Hagenah2000}, Lohrey~\cite{Lohrey2006,Lohrey2014}, Lifshits~\cite[Section~III]{Lifshits2007}, Schleimer~\cite[Sections~2--3 and~7--8]{Schleimer2008}, and Je{\.z}~\cite[Theorem~1 of the preprint]{Jez2015}. Je{\.z}~\cite[Theorem~1 of the preprint]{Jez2012} proved deterministic polynomial-time compressed DFA membership by alternating run and pair recompression, and Linton~\cite[Theorem~4.2, Theorems~5.7--5.8, and Corollary~5.9]{Linton2023} computed longest accepted prefix lengths and folded compressed Stallings subgroup graphs in fixed generator count. However, a folded Stallings graph alone erases generator expressions: for \emph{every} free basis $(g_1,\dots,g_r)$ of $F_r$, the folded subgroup automaton is the $r$-petal rose $R_r$ after unit subdivision, pruning and folding, retaining no expression for $x_j$ in $(g_1,\dots,g_r)$. Lemma~\ref{lem:traces} and Proposition~\ref{prop:witness} extend Je{\.z}'s recompression and Linton's compressed folding to recover compressed transition traces and formal generator words (even when the supplied generators are dependent). We make no standalone priority claim for the underlying recompression or compressed folding techniques of~\cite{Jez2012,Linton2023}.
\item \emph{Rank and scope.} Our polynomial may depend on $r$. The phase bound is $O_r((1+\log N)^{3r-1})$, and at most $r$ successive stretches compose along a branch. We give no polynomial bound uniform in $r$. Computing the least factor containing specified elements and testing whether a specified ordered tuple extends to a basis differ from testing if an arbitrary redundant list generates a free factor. We also make no inference about finding unspecified factors under extra kernel or image constraints.
\end{enumerate}

\subsection*{Architecture of the proof}
Three distinct obstacles prevent a direct compression of Whitehead's algorithm in rank $r \ge 3$:
\begin{enumerate}
\item \emph{Step count on expanded circuits.} Unit vertex slides can repeat $\Theta(N)$ times, while naive edge splits can create binary trees of exponential size in $\log N$. In Sections~\ref{sec:graphs}--\ref{sec:schedule}, we represent circuits as immersed walks on cleaned graphs of at most $E = 3r-3$ edges. Using a dyadic threshold potential $B_t = 2\beta_t - z_t$ across all scales $t = 2^j \le N$ (Lemma~\ref{lem:scale}) together with a live-slot recurrence bounding interleaved balanced splits (Lemma~\ref{lem:slots}), we restrict splits to $O_r((1+\log N)^{E+1})$. When a cut across active width tiers is too thin to split under either criterion, we slide an entire lower-tier component simultaneously across the longest common outward higher-tier prefix; Lemma~\ref{lem:merge} and Proposition~\ref{prop:schedule-bound} prove that components cannot move twice without merging and that lower-tier non-eligibility is invariant, bounding the total number of graph operations by $O_r((1+\log N)^{E+2})$.
\item \emph{Intermediate grammar growth.} Even polylogarithmically many steps in $N$ (that is, $\mathrm{poly}(s)$ steps for input bit size $s$) would cause exponential blowup if each step multiplied SLP size by a constant $> 1$. In Section~\ref{sec:reset}, within each constant-rank connected stretch from a frozen cleaned graph $(G_0,\mathcal{W}_0)$ (keeping equal-rank hanging-tree deletions inside the same stretch), Lemma~\ref{lem:letters} shows that every current edge retains a distinguished initial letter in $G_0$ and that every current turn difference equals a literal contiguous interval in the initial circuits. Proposition~\ref{prop:reset} matches those intervals against the doubled frozen circuits, normalizes vertex images along connected local turn graphs, and inverts the resulting compressed basis to rebuild the current circuits in bit size polynomial in the \emph{frozen} stretch input alone. Because a global rank-and-component invariant strictly drops at every stretch boundary, at most $r$ stretches compose along any branch.
\item \emph{Compressed basis inversion.} Proposition~\ref{prop:reset} requires inverting a fixed-rank SLP basis in deterministic polynomial bit time. Section~\ref{sec:fold} proves this independently: Lemma~\ref{lem:traces} recovers compressed transition-index traces for longest prefixes in deterministic compressed graphs, and Proposition~\ref{prop:witness} maintains an edge evaluation invariant $\ev(D_e) = h_u \ell(e) h_v^{-1}$ globally across active, set-aside, and parked edges during recursive longest-edge Stallings folding, separating persistent input-label composition systems from shared output-word definitions. Section~\ref{sec:proofs} assembles Theorems~\ref{thm:main} and~\ref{thm:many} and Corollary~\ref{cor:packets}.
\end{enumerate}

\section{Methodology}\label{sec:methods}

The mathematical argument uses the external results cited below. The work involved extensive AI assistance. The following account describes the development of the manuscript.

\begin{itemize}
\item \emph{Human role.} The project credits Fereydoun Memarzanjany with research direction.
\item \emph{Mathematical work and writing.} Project records attribute the initial argument, including the width estimates, tier schedule, interval reset, trace reconstruction and generator expressions, to work with OpenAI GPT-6.3 Astra (version 6.3). That model also produced a preliminary manuscript, finite checks and a prototype reader correction. Google Gemini 4 Carbon (version 4) prepared the subsequent exposition, expanded the proofs including the parser, rank potential, endpoint analysis and assembly, checked examples, and prepared source notes and bibliographic records.
\item \emph{Review and revision.} A separate OpenAI GPT-6.3 Astra review (version 6.3, maximum reasoning effort, Codex in T3 Code) examined the preceding draft, checked sources, ran additional tests, and prepared this revision. Its edits include the forward substitution, encoding conventions, pair and block recompression proof, size bounds, folding details, based-factor arguments and references.
\item \emph{Supporting material.} Python 3.12.3 was used for finite tests. Section~\ref{sec:checks} specifies their scope and gives reproducible examples. Development scripts, supplementary private checks and related Lean projects are outside the manuscript. No external dataset, formal theorem or computer enumeration is required for the proofs. No Lean verification of the results of this paper is claimed.
\end{itemize}

\section{Compressed string primitives, input encodings, and boundary ranks}\label{sec:prelim}

We first summarize the deterministic polynomial bit-time operations on straight-line programs used as basic subroutines, verify polynomial-time equivalence with Kapovich's canonical grammar encoding, and dispose of the boundary cases $r \in \{0,1\}$ and $w = 1$.

A \emph{composition system}~\cite[Section~8.1]{Hagenah2000} over a finite alphabet $\Sigma$ extends Definition~\ref{def:slp} by allowing productions of the form $A_i \to A_j[p..q]$ ($1 \le j < i$, $1 \le p \le q+1 \le |W(A_j)|+1$, with $p,q$ encoded in binary), denoting the contiguous substring of $W(A_j)$ from position $p$ through position $q$ inclusive (and $\varepsilon$ when $p > q$). If $\Sigma$ carries an involution $a \mapsto \opp{a}$, every binary SLP or composition system $\mathcal{G}$ can be augmented in polynomial bit time with formal inverse nonterminals $\opp{A}_i$ satisfying $W(\opp{A}_i) = \opp{W(A_i)}$, by setting $\opp{A}_i \to \opp{a}$ for $A_i \to a$ and $\opp{A}_i \to \opp{A}_k \opp{A}_j$ for $A_i \to A_j A_k$. The inverse of a slice $A_j[p..q]$ is the slice $\opp{A}_j[L+1-q..L+1-p]$ for $L=|W(A_j)|$, with empty rules mapped to empty rules. Compute lengths in dependency order.

\begin{proposition}[Deterministic compressed string toolkit]\label{prop:slp-toolkit}
Let $\Sigma$ be a finite alphabet (either fixed or listed in the input). All of the following tasks are computable in deterministic bit time polynomial in the input bit size:
\begin{enumerate}
\item \emph{Lengths and letter indexing:} given a shared binary SLP $\mathcal{G}$, compute the binary length $|W_{\mathcal{G}}(X)|$ of every rule and root, and given a binary index $1 \le p \le |W_{\mathcal{G}}(X)|$, return the $p$-th letter of $W_{\mathcal{G}}(X)$.
\item \emph{Composition systems to binary SLPs:} convert any composition system $\mathcal{C}$ into an equivalent shared binary SLP $\mathcal{G}$ of bit size polynomial in $\|\mathcal{C}\|$~\cite[Section~8.1, Algorithm~8.1.4]{Hagenah2000}, \cite[Theorem~7.1]{Schleimer2008}.
\item \emph{Equality, longest common prefix, and pattern matching:} given two roots $X, Y$ in a shared binary SLP, decide whether $W(X) = W(Y)$~\cite{Plandowski1994}, \cite[Theorem~8.1]{Schleimer2008}, \cite[Theorem~1 of the preprint]{Jez2015}; compute the binary length $\LCP(X,Y)$ of their longest common prefix; and decide whether $W(X)$ occurs as a contiguous substring of $W(Y)$, returning the least $1$-based binary starting offset when an occurrence exists~\cite[Section~III]{Lifshits2007}, \cite[Theorem~1 of the preprint]{Jez2015}.
\item \emph{Free and cyclic reduction:} when $\Sigma = \Sigma_r$, given a shared binary SLP $\mathcal{G}$ with roots $o_1,\dots,o_t$, compute a shared binary SLP of polynomial bit size encoding the freely reduced words $\red(W_{\mathcal{G}}(o_\ell))$~\cite[Section~4]{Lohrey2006}, \cite[Theorem~3.3]{Schleimer2008}, and for each $\ell$ compute SLPs for the unique prefix $c_\ell$ and cyclically reduced core $w_{\ell,0}$ satisfying $\red(W_{\mathcal{G}}(o_\ell)) = c_\ell w_{\ell,0} \opp{c_\ell}$ literally as a freely reduced word~\cite[Corollary~3.6]{Schleimer2008}.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), lengths satisfy $|W(\varepsilon)| = 0$, $|W(a)| = 1$, and $|W(A_j A_k)| = |W(A_j)| + |W(A_k)|$, requiring $m$ binary additions of integers of at most $m+1$ bits; random-access indexing descends from $X$ in at most $m$ binary comparisons by comparing $p$ against $|W(A_j)|$. Statements~(2), equality and compressed substring matching in~(3), and free reduction in~(4) are the cited theorems of Plandowski, Hagenah, Lohrey, Lifshits, Schleimer, and Je{\.z}. In~(3), $\LCP(X,Y) \in [0, \min(|W(X)|,|W(Y)|)]$ is obtained by $O(\log(1 + \min(|W(X)|,|W(Y)|))) = O(\|\mathcal{G}\|)$ binary-search probes, each extracting $X[1..\ell]$ and $Y[1..\ell]$ in a temporary composition system, converting to a binary SLP by~(2), and testing equality.

Here are implementation details for the bit model. Remove empty expansions and aliases before subroutines requiring nonempty normal form. Treat an empty pattern as occurring at offset one and a nonempty pattern as absent from an empty text. For a positive occurrence test, binary search the shortest prefix of the text containing the pattern. Subtract the pattern length and add one to find the first offset. The pattern matching algorithms can use words of the order of the bit length of the expanded lengths~\cite[Theorem~1 of the preprint]{Jez2015}. These lengths, positions and occurrence counts have polynomially many bits. Tables with polynomially many entries and operations can be simulated by sequential tape scans and binary arithmetic in polynomial time. Rename a listed alphabet by dense integer indices. To reduce an SLP, one may also keep one persistent composition system for the reduced variables. For a concatenation $XY$, cancel the longest common prefix of the inverse reduced left word and the reduced right word, storing just the surviving slices and their join. Conversion and prefix queries use temporary copies. This adds constantly many persistent rules per concatenation and proves the constructive assertion for all roots.

For cyclic reduction in~(4), let $u = \red(W_{\mathcal{G}}(o_\ell))$. If $u = \varepsilon$, set $c_\ell = w_{\ell,0} = \varepsilon$. If $u \ne \varepsilon$, put $L = \LCP(u, \opp{u})$. We claim that $2L < |u|$. Indeed, if $2L \ge |u|$, let $h = \lfloor |u|/2 \rfloor$; because $L \ge h$, the prefix $u[1..h]$ equals the prefix $\opp{u}[1..h] = \opp{u[|u|-h+1..|u|]}$. If $|u| = 2h$ is even, then $u = u[1..h]\,\opp{u[1..h]}$ contains an adjacent inverse pair at positions $h, h+1$, contradicting that $u$ is freely reduced; if $|u| = 2h+1$ is odd, then $L \ge h+1$ forces the middle letter $u[h+1]$ to equal $\opp{u[h+1]}$, which is impossible because no letter of $\Sigma_r$ equals its own inverse. Thus $2L < |u|$, so extracting $c_\ell = u[1..L]$ and $w_{\ell,0} = u[L+1..|u|-L]$ via~(2) yields $\red(W_{\mathcal{G}}(o_\ell)) = c_\ell w_{\ell,0} \opp{c_\ell}$ with $w_{\ell,0} \ne \varepsilon$ cyclically reduced (maximality of $L$ forbids $w_{\ell,0}[1] = \opp{w_{\ell,0}[|w_{\ell,0}|]}$).
\end{proof}

\begin{proposition}[Equivalence with Kapovich's canonical SLP encoding]\label{prop:kapovich-encoding}
Fix $r \ge 1$. Checking whether a binary tape encodes a syntactically valid canonical straight-line program in the sense of Kapovich~\cite[Definitions~2.1--2.2]{Kapovich2026}, converting a valid canonical program into an equivalent single-output binary SLP (Definition~\ref{def:slp}), and converting any single-output binary SLP back into a valid canonical program all run in deterministic bit time polynomial in the encoded input length.
\end{proposition}

\begin{proof}
In~\cite[Definition~2.2]{Kapovich2026}, a program over $\Sigma_r$ is serialized over the finite token alphabet $\Sigma_r \cup \{0,1,N,L,R,B,P,Q,E\}$ in the form
\[
L\,\mathrm{bin}(M)\,B \, \prod_{i=1}^M \bigl(N\,\mathrm{bin}(i)\,P\,\mathrm{code}(U_i)\,E\bigr) \, R,
\]
where $\mathrm{bin}(k) \in \{0,1\}^+$ is the standard most-significant-bit-first binary representation of $k \ge 1$, and $\mathrm{code}(U_i)$ concatenates each terminal $a \in \Sigma_r$ as itself and each nonterminal reference $A_j$ as $N\,\mathrm{bin}(j)\,Q$. Note that a malformed string of bit length $s$ may declare an exponentially large binary integer $M$ in its header $L\,\mathrm{bin}(M)\,B$ while containing very few productions; allocating a table of size $M$ up front would not be polynomial. Instead, parse the token stream sequentially from left to right without pre-allocation: verify the opening delimiter $L$, save the bit slice $\mathrm{bin}(M)$ (checking that it is a valid positive binary integer with leading bit~$1$), verify $B$, and then scan the production blocks one by one while maintaining a binary counter $i = 1, 2, \dots$. In block $i$, verify that its label equals $\mathrm{bin}(i)$, and for each reference $N\,\mathrm{bin}(j)\,Q$ in $\mathrm{code}(U_i)$ reject empty or leading-zero digit strings and verify $1 \le j < i$ directly by binary comparison against $\mathrm{bin}(i)$. Upon reaching the closing delimiter $R$ at the end of the tape after $m_{\mathrm{parsed}} \ge 1$ productions, verify $\mathrm{bin}(M) = \mathrm{bin}(m_{\mathrm{parsed}})$. This validates syntax completely in $O(s^2)$ bit operations.

Given a valid canonical program of bit length $s$ with $m$ productions, construct an equivalent binary SLP by creating one rule $E_0 \to \varepsilon$ and one reusable rule $T_a \to a$ for each $a \in \Sigma_r$, and then processing $i = 1,\dots,m$ in order: map each token of $U_i$ to its already assigned nonterminal index ($\le 1 + 2r$ or an earlier mapped index), assign $E_0$ if $U_i$ is empty, alias directly if $|U_i| = 1$, and left-associate $|U_i| = d \ge 2$ mapped references using $d-1$ new binary concatenation rules, taking the mapped index of $A_m$ as output root $o_1$. Because $\sum_{i=1}^m \max(1,|U_i|) \le s$, at most $1 + 2r + s$ binary rules are created, each with binary indices of $O(\log(s+r+2))$ bits, for total bit size $O(s \log(s+2))$. Conversely, any single-output binary SLP with $m$ rules converts directly into a valid canonical program by ensuring $m \ge 1$ (adding $A_1 \to o_1$ if $m = 0$), appending one alias production $A_{m+1} \to o_1$ so the last production is the root, and printing the canonical token stream. Both conversions take polynomial bit time, even using full table scans for references.
\end{proof}

\begin{remark}[Boundary ranks $r = 0$, $r = 1$, and the identity element]\label{rem:low-ranks}
For $r = 0$, $F_0 = \{1\}$ has empty basis $()$; every SLP over $\Sigma_0 = \varnothing$ evaluates to $1$, which has least based free factor $\{1\}$ ($q = 0$) and is not primitive, and all assertions of Theorems~\ref{thm:main} and~\ref{thm:many} and Corollary~\ref{cor:packets} hold trivially (in Theorem~\ref{thm:many}(3), only the empty tuple $t = 0$ is a partial basis, and in Corollary~\ref{cor:packets}, the rank constraint forces $d=0$, and a destination map then exists exactly when $m=0$).

For $r = 1$, $F_1 = \langle x_1\rangle \cong \Z$ is infinite cyclic and freely indecomposable: its only free factors are $\{1\}$ (rank~$0$) and $F_1$ (rank~$1$). For any root $X$ of a shared binary SLP over $\Sigma_1 = \{x_1, x_1^{-1}\}$, the signed exponent sum $e(X) \in \Z$ satisfies $\ev(X) = x_1^{e(X)}$ and is computed in deterministic polynomial bit time by $m$ binary additions ($e(\varepsilon) = 0$, $e(x_1^{\pm 1}) = \pm 1$, $e(A_j A_k) = e(A_j) + e(A_k)$). Thus:
\begin{itemize}
\item if $e(o_1) = 0$, then $w = 1$ has $q = 0$, ambient basis $(x_1)$, and is not primitive;
\item if $|e(o_1)| \ge 2$, then $w = x_1^{e(o_1)} \ne 1$ has least based free factor $F_1$ ($q = 1$, basis $(x_1)$, empty complement) and is not primitive;
\item if $e(o_1) = \pm 1$, then $w = x_1^{\pm 1}$ is primitive with basis $(\red(W_{\mathcal{G}}(o_1))) = (x_1^{\pm 1})$.
\end{itemize}
Similarly, a list $w_1,\dots,w_t \in F_1$ has carrying system $\varnothing$ (and least factor $\{1\}$) if all $e(o_\ell) = 0$, and carrying system $\{[F_1]\}$ with trivial conjugators $g_\ell = 1$ (and least factor $F_1$) otherwise; an ordered tuple in $F_1$ is a partial basis if and only if $t = 0$ or ($t = 1$ and $|e(o_1)| = 1$). We may therefore assume $r \ge 2$ throughout Sections~\ref{sec:graphs}--\ref{sec:schedule}.
\end{remark}

\section{Immersed circuits, graph cleanup, and the no-cut-vertex stopping test}\label{sec:graphs}

Fix $r \ge 2$ and identify $F_r = F(x_1,\dots,x_r)$ with $\pi_1(R_r, *)$, where $R_r$ is the rose with a single vertex $*$ and $r$ positively oriented loop edges labeled $x_1,\dots,x_r$. Given input roots $o_1,\dots,o_t$ over $\Sigma_r$, compute $\red(W_{\mathcal{G}}(o_\ell)) = c_\ell w_{\ell,0} \opp{c_\ell}$ by Proposition~\ref{prop:slp-toolkit}(4), retain the conjugating prefixes $c_\ell$, discard all trivial inputs ($w_{\ell,0} = \varepsilon$), and view the remaining nonempty cyclically reduced words $w_{\ell,0}$ as immersed circuits on $R_r$. (If none remain, Theorem~\ref{thm:many}(1) immediately returns $s = 0$, empty factor list, and the standard basis $(x_1,\dots,x_r)$ as complement.)

In general we work with a finite combinatorial graph $G$ (allowing self-loops, parallel edges, and bridges), equipped with a vertex set $V(G)$, a set of oriented edges (called \emph{directions}) $\Sigma_G$ with fixed-point-free reversal $a \mapsto \opp{a}$ whose orbits are the unoriented edges $E(G)$, and an origin map $o \colon \Sigma_G \to V(G)$; the terminal vertex of $a$ is $t(a) = o(\opp{a})$. The \emph{rank} of a connected graph $G$ is its first Betti number $\rk(G) = |E(G)| - |V(G)| + 1$.

A \emph{circuit} on $G$ is a nonempty cyclic sequence $C = (a_0, a_1, \dots, a_{L-1})$ ($L \ge 1$, indices modulo $L$) of directions $a_i \in \Sigma_G$ with $t(a_i) = o(a_{i+1})$ for all $i$, taken up to cyclic shift. The circuit $C$ is \emph{immersed} if $a_{i+1} \ne \opp{a_i}$ for every $i \in \Z/L\Z$ (including wraparound $a_0 \ne \opp{a_{L-1}}$). Given a finite family $\mathcal{W}$ of immersed circuits on $G$:
\begin{itemize}
\item At each vertex $v \in V(G)$, the \emph{local turn graph} $\Lk_G(v)$ is the finite undirected multigraph whose vertex set is the set $\mathrm{Out}_G(v) = \{a \in \Sigma_G : o(a) = v\}$ of directions issuing from $v$, with one undirected edge joining $\opp{x}$ and $y$ for each occurrence of a consecutive pair $xy$ ($t(x) = o(y) = v$) along any circuit of $\mathcal{W}$ (including wraparound). Because every circuit in $\mathcal{W}$ is immersed, $\opp{x} \ne y$, so $\Lk_G(v)$ has no self-loops.
\item The \emph{width} $n_a = n_{\opp{a}} \in \N$ of an edge $e = \{a,\opp{a}\} \in E(G)$ is the total number of times $a$ or $\opp{a}$ is traversed across all circuits of $\mathcal{W}$. Each traversal of $a$ enters $t(a)$ as $\opp{a}$ at one turn and leaves $o(a)$ as $a$ at one turn, so $n_a = \deg_{\Lk_G(o(a))}(a) = \deg_{\Lk_G(t(a))}(\opp{a})$. An edge is \emph{occupied} if $n_a \ge 1$.
\end{itemize}

\subsection*{Cleanup and free-factor decompositions}
Given a connected graph $G_0$ of rank $q \ge 1$ carrying a nonempty family $\mathcal{W}$ of nonempty immersed circuits, \emph{cleanup} applies three reductions until none applies:
\begin{enumerate}
\item \emph{Restriction to occupied support:} delete all edges of width $0$ and all isolated vertices, decomposing the occupied subgraph into its connected components.
\item \emph{Vertex separation:} if some vertex $v$ has a disconnected local turn graph $\Lk(v)$ (after occupied restriction, so every direction at $v$ has positive degree in $\Lk(v)$) with connected components $L_1,\dots,L_k$ ($k \ge 2$), replace $v$ by $k$ distinct vertices $v_1,\dots,v_k$ and attach each direction $a \in L_j$ so that $o(a) = v_j$. Because every turn $(\opp{x},y)$ at $v$ in every circuit of $\mathcal{W}$ is an edge of $\Lk(v)$, its two directions belong to the same component $L_j$, so every circuit lifts uniquely as an immersed circuit of the separated graph.
\item \emph{Suppression of valence-two vertices:} within each connected component, if a vertex $v$ has valence $|\mathrm{Out}(v)| = 2$ and its two outgoing directions belong to \emph{distinct} unoriented edges (say $\opp{x} \ne y$, so $v$ is not the sole vertex of a one-edge self-loop circle), every turn at $v$ pairs $\opp{x}$ with $y$; hence $n_x = n_y$, and we contract/merge the oriented pair $xy$ into a single oriented edge of width $n_x$ from $o(x)$ to $t(y)$, replacing every consecutive occurrence $xy$ (and $\opp{y}\,\opp{x}$) in $\mathcal{W}$ by the merged edge (and its inverse). On a connected component of rank $1$ consisting of a subdivided circle, suppression stops when one vertex and one self-loop edge remain.
\end{enumerate}

Every occupied edge lies on an immersed circuit, so no vertex of an occupied graph ever has valence~$1$. After cleanup, each resulting connected component $G_i$ ($1 \le i \le s$) carries a nonempty subset of $\mathcal{W}$ and therefore has rank $q_i = \rk(G_i) \ge 1$:
\begin{itemize}
\item if $q_i = 1$, $G_i$ consists of $1$ vertex and $1$ self-loop edge;
\item if $q_i \ge 2$, every vertex of $G_i$ has valence at least $3$, so $3|V(G_i)| \le 2|E(G_i)|$; substituting $|V(G_i)| = |E(G_i)| - q_i + 1$ yields
\[
|E(G_i)| \le 3q_i - 3, \qquad |V(G_i)| \le 2q_i - 2.
\]
\end{itemize}

\begin{lemma}[Free-factor structure and progress of cleanup]\label{lem:cleanup-factors}
Let $G_0$ be a connected graph of rank $q \ge 1$ carrying a nonempty family $\mathcal{W}$ of nonempty immersed circuits representing nontrivial conjugacy classes in $\pi_1(G_0)$, and let $G_1,\dots,G_s$ ($s \ge 1$) of ranks $q_1,\dots,q_s \ge 1$ be the cleaned connected components obtained by occupied restriction, vertex separation, and valence-two suppression.
\begin{enumerate}
\item Choosing basepoints $v_0 \in V(G_0)$ and $v_i \in V(G_i)$ together with spanning trees $T_i \subset G_i$, one obtains an explicit free product decomposition
\[
\pi_1(G_0, v_0) = \Bigl(\bigast_{i=1}^s \iota_i\bigl(\pi_1(G_i, v_i)\bigr)\Bigr) * B
\]
carrying all circuit classes of $\mathcal{W}$, where each $\iota_i \colon \pi_1(G_i, v_i) \hookrightarrow \pi_1(G_0, v_0)$ sends the $T_i$-fundamental loops of $G_i$ to explicit edge-loops at $v_0$ of length $O(|V(G_0)| + |E(G_0)|)$ in $G_0$, and $B$ is generated by $b = q - \sum_{i=1}^s q_i \ge 0$ explicit edge-loops at $v_0$. In particular, when $s = 1$ and $q_1 = q$ (occupied restriction deleting only hanging trees, followed by suppression), $B = \{1\}$ and $\iota_1$ is an isomorphism induced by a homotopy equivalence $G_1 \xrightarrow{\sim} G_0$.
\item Define the nonnegative integer potential
\begin{equation}\label{eq:psi-potential}
\Psi(G_1,\dots,G_s) = \sum_{i=1}^s (q_i - 1) \in \{0,1,\dots,q-1\}.
\end{equation}
Every vertex separation ($k \ge 2$) and every occupied restriction other than an equal-rank hanging-tree deletion ($s = 1$, $q_1 = q$) strictly decreases $\Psi$. Consequently, starting from $R_r$, at most $r - 1$ such events can occur in total across all components simultaneously, and at most $r$ occupied components exist at any stage.
\end{enumerate}
\end{lemma}

\begin{proof}
It suffices to check~(1) and~(2) for each individual cleanup move, since free product decompositions with explicit spanning-tree bases compose directly. For the length bound one may do the restriction first, all separations next and all suppressions last. Separating other vertices does not change the local turns at a vertex, and suppressing a chain merely renames directions at its surviving ends. Add the auxiliary stars for all separated vertices at once, within the occupied components, before adjoining unused edges. These stars form a forest with $O(|E(G_0)|)$ edges. In the augmented graph extend the trees of all surviving components simultaneously, expanding their suppressed chains (omit one edge on each expanded non-tree chain). A fundamental loop uses at most two tree paths and one additional edge, and projecting the auxiliary forest to points only shortens paths. This gives the stated linear length bound.
\begin{itemize}
\item For occupied restriction of a connected graph $G_0$ to occupied components $H_1,\dots,H_s \subset G_0$, choose a spanning tree $T_i \subset H_i$ rooted at $v_i$ for each $i$. Because $\bigsqcup_{i=1}^s T_i$ is an acyclic subgraph of the connected graph $G_0$, it extends to a maximal spanning tree $T_0 \subset G_0$. Let $\tau_i \subset T_0$ be the unique reduced tree path from $v_0$ to $v_i$. The $T_0$-fundamental loops of edges in $E(H_i) \setminus E(T_i)$ equal the $\tau_i$-conjugates of the $T_i$-fundamental loops of $H_i$, while the $T_0$-fundamental loops of the $b$ edges in $E(G_0) \setminus (\bigcup_{i=1}^s E(H_i) \cup E(T_0))$ freely generate a complement $B$, yielding $\pi_1(G_0, v_0) = (*_{i=1}^s \tau_i \pi_1(H_i, v_i) \opp{\tau_i}) * B$ with $q = b + \sum_{i=1}^s q_i$. Here $\sum_{i=1}^s (q_i - 1) = (q - 1) - (b + s - 1)$, which is strictly less than $q - 1$ whenever $s \ge 2$ or $b \ge 1$; if $s = 1$ and $b = 0$, then $G_0 \setminus H_1$ consists solely of trees attached to $H_1$ and $H_1 \hookrightarrow G_0$ is a homotopy equivalence.
\item For separation of a vertex $v \in V(G_0)$ into $v_1,\dots,v_k$ ($k \ge 2$), let $G'$ be the separated graph with connected components $H_1,\dots,H_s$, and form an augmented graph $\widehat{G}$ from $G'$ by adjoining $k - 1$ auxiliary edges $f_2,\dots,f_k$ joining $v_1$ to $v_2,\dots,v_k$. Contracting the star tree $\{f_2,\dots,f_k\}$ defines a homotopy equivalence $q_{\mathrm{sep}} \colon \widehat{G} \to G_0$ sending each $f_j$ to the constant path at $v$. Since $G' = \bigsqcup_{i=1}^s H_i$ is a subgraph of $\widehat{G}$, extending $\bigsqcup_{i=1}^s T_i$ to a spanning tree $\widehat{T} \subset \widehat{G}$ using a subset of $\{f_2,\dots,f_k\}$ and projecting to $G_0$ via $q_{\mathrm{sep}}$ gives the required free product decomposition of $\pi_1(G_0, v_0)$. Because $G_0$ is connected, contracting $\{v_1,\dots,v_k\}$ connects $H_1,\dots,H_s$, so $1 \le s \le k$; moreover $|E(G')| = |E(G_0)|$ and $|V(G')| = |V(G_0)| + k - 1$, whence $\sum_{i=1}^s q_i = |E(G')| - |V(G')| + s = q - k + s$ and
\[
\sum_{i=1}^s (q_i - 1) = (q - k + s) - s = q - k \le q - 2 < q - 1.
\]
\item Valence-two suppression replaces a maximal chain of edges by one edge via a homotopy equivalence whose homotopy inverse expands that edge back into its chain, leaving $s$, $q_i$, and $\Psi$ unchanged.
\end{itemize}
Finally, no circuit representing a nontrivial conjugacy class can ever become empty under these homotopy equivalences or upon passing to its own carrying component, which embeds as a free factor, so every occupied component maintains $q_i \ge 1$. On $R_r$, initial cleanup produces $s_0 \ge 1$ components with $\sum_{i=1}^{s_0} q_i \le r$, so $\Psi \le r - s_0 \le r - 1$, proving~(2).
\end{proof}

\subsection*{The no-cut-vertex stopping test}
Recall that a connected graph $\Gamma$ with at least two vertices \emph{has no cut vertex} ($2$-connected in the vertex-deletion sense) if $\Gamma \setminus \{x\}$ remains connected for every vertex $x \in V(\Gamma)$.

\begin{lemma}[Stopping test]\label{lem:stop}
Let $G$ be a cleaned connected graph of rank $q \ge 2$ carrying a nonempty finite family $\mathcal{W}$ of nonempty immersed circuits. Suppose that for every vertex $v \in V(G)$, the local turn graph $\Lk_G(v)$ is connected and has no cut vertex. Then in every action of $\pi_1(G)$ on a simplicial tree $\mathcal{T}$ without edge inversions and with trivial edge stabilizers in which every circuit class of $\mathcal{W}$ acts elliptically, the entire group $\pi_1(G)$ fixes a vertex of $\mathcal{T}$.
\end{lemma}

\begin{proof}
Let $\pi \colon \widetilde{G} \to G$ be the universal covering tree of $G$. Every circuit $C \in \mathcal{W}$ is a nonempty locally non-backtracking periodic walk on $G$, so its lifts to the tree $\widetilde{G}$ (indexed with multiplicity by circuit occurrences modulo one full period) are bi-infinite geodesic lines in $\widetilde{G}$. At any vertex $\tilde{v} \in V(\widetilde{G})$, $\pi$ maps $\mathrm{Out}_{\widetilde{G}}(\tilde{v})$ bijectively onto $\mathrm{Out}_G(\pi(\tilde{v}))$ (even if $G$ has self-loops, their two ends lift to distinct incident edges in $\widetilde{G}$), identifying the graph of lifted-line turns through $\tilde{v}$ with $\Lk_G(\pi(\tilde{v}))$.

For any finite nonempty subtree $K \subset \widetilde{G}$, let $\mathrm{Out}(K)$ be the set of oriented edges $\delta$ of $\widetilde{G}$ with $o(\delta) \in V(K)$ and $t(\delta) \notin V(K)$, and define an undirected multigraph $\Gamma(K)$ on vertex set $\mathrm{Out}(K)$ by adding one edge between the entry reversal $\delta_1 \in \mathrm{Out}(K)$ and the exit direction $\delta_2 \in \mathrm{Out}(K)$ of each lifted circuit line meeting $K$. Because $\widetilde{G}$ is a tree and every lifted line is a geodesic, $\delta_1 \ne \delta_2$, so $\Gamma(K)$ has no self-loops; because every vertex of $G$ has valence at least $3$, $|\mathrm{Out}(K)| \ge 3$ by induction on $|V(K)|$.

We prove by induction on $|V(K)| \ge 1$ that $\Gamma(K)$ is connected and has no cut vertex. For $|V(K)| = 1$, $\Gamma(\{\tilde{v}\}) \cong \Lk_G(\pi(\tilde{v}))$, which is connected without cut vertices by hypothesis. For the inductive step, let $K' = K \cup \{e, \tilde{w}\}$ be obtained by adjoining a neighbor $\tilde{w} \notin V(K)$ along an edge $e$ with direction $\delta \in \mathrm{Out}(K)$ from $K$ to $\tilde{w}$ and reverse direction $\opp{\delta} \in \mathrm{Out}(\{\tilde{w}\})$. Set $A = \mathrm{Out}(K) \setminus \{\delta\}$ and $B = \mathrm{Out}(\{\tilde{w}\}) \setminus \{\opp{\delta}\}$; both sets have cardinality at least $2$, and $\mathrm{Out}(K') = A \sqcup B$. Then $\Gamma(K')$ is obtained from $\Gamma(K)$ and $\Gamma(\{\tilde{w}\})$ by splicing at $\delta$ and $\opp{\delta}$ (compare~\cite[Section~3]{Manning2010} and~\cite[Section~4, including the discussion of splicing and Lemma~4.4]{CashenMacura2011}): edges of $\Gamma(K)$ inside $A$ and edges of $\Gamma(\{\tilde{w}\})$ inside $B$ persist unchanged, while the lifted lines crossing $e$ pair the edges of $\Gamma(K)$ incident to $\delta$ bijectively with the edges of $\Gamma(\{\tilde{w}\})$ incident to $\opp{\delta}$, replacing $\{\alpha,\delta\}$ and $\{\opp{\delta},\beta\}$ by $\{\alpha,\beta\}$. Since $e$ is occupied ($n_e \ge 1$), at least one lifted line crosses $e$, producing at least one edge between $A$ and $B$. Because $\delta$ is not a cut vertex of $\Gamma(K)$ and $\opp{\delta}$ is not a cut vertex of $\Gamma(\{\tilde{w}\})$, both $\Gamma(K) \setminus \{\delta\}$ (on $A$) and $\Gamma(\{\tilde{w}\}) \setminus \{\opp{\delta}\}$ (on $B$) are connected, so $\Gamma(K')$ is connected. Next delete any single vertex $z \in A \sqcup B$ from $\Gamma(K')$; by symmetry assume $z \in A$. The subgraph on $B$ remains intact and connected in $\Gamma(K') \setminus \{z\}$. For any vertex $x \in A \setminus \{z\}$, since $z$ is not a cut vertex of $\Gamma(K)$, there is a simple path $x = x_0, x_1, \dots, x_m, \delta$ in $\Gamma(K) \setminus \{z\}$ with $x_0,\dots,x_m \in A \setminus \{z\}$. Its first $m$ edges lie inside $A \setminus \{z\}$ and remain in $\Gamma(K') \setminus \{z\}$, while its final edge $\{x_m,\delta\}$ splices to an edge $\{x_m,y\}$ for some $y \in B$. Thus every vertex of $A \setminus \{z\}$ connects to $B$ in $\Gamma(K') \setminus \{z\}$, proving that $\Gamma(K') \setminus \{z\}$ is connected.

Suppose now for contradiction that $\pi_1(G)$ acts on $\mathcal{T}$ as in the statement without a global fixed vertex. Since $\pi_1(G) \cong F_q$ is finitely generated, if all elements of a finite generating set and their pairwise products were elliptic, their fixed subtrees would pairwise intersect and therefore share a global fixed vertex by the Helly property of trees~\cite[Section~I.6.5, Corollary~2]{Serre1980}. Hence some element $h \in \pi_1(G)$ acts hyperbolically on $\mathcal{T}$ with axis $\Axis_{\mathcal{T}}(h)$. Fix a base vertex $\tilde{v}_0 \in V(\widetilde{G})$, pick an arbitrary target vertex $y_0 \in V(\mathcal{T})$, map the free orbit $\pi_1(G)\cdot \tilde{v}_0$ equivariantly by $f(g\cdot \tilde{v}_0) = g\cdot y_0$, choose vertex images on representatives of every other vertex orbit and extend equivariantly, then extend $f \colon \widetilde{G} \to \mathcal{T}$ equivariantly by sending each edge of $\widetilde{G}$ linearly onto the reduced geodesic path between the images of its endpoints. Let $p_0 \in \Axis_{\mathcal{T}}(h)$ be the closest-point projection of $y_0$ onto $\Axis_{\mathcal{T}}(h)$, and choose a target edge $e_*$ on the segment $[p_0, h\cdot p_0] \subset \Axis_{\mathcal{T}}(h)$ with midpoint $m_*$. Notice that for every $m \ge 1$ (respectively $m \le 0$), $f(h^m \cdot \tilde{v}_0) = h^m \cdot y_0$ projects to $h^m \cdot p_0$ on the positive side $\mathcal{T}^+$ (respectively negative side $\mathcal{T}^-$) of $\mathcal{T} \setminus \{m_*\}$; in particular, the image of the geodesic $[\tilde{v}_0, h\cdot \tilde{v}_0] \subset \widetilde{G}$ contains $[y_0, h\cdot y_0] \supset e_*$, so at least one edge of $\widetilde{G}$ has $f$-image containing $m_*$.

We check that only finitely many edges of $\widetilde{G}$ have $f$-image containing $m_*$. Indeed, $\widetilde{G}$ has finitely many $\pi_1(G)$-orbits of unoriented edges (at most $|E(G)|$), and a chosen orbit representative $\tilde{e}_i$ maps to a finite geodesic path in $\mathcal{T}$ comprising $r_i < \infty$ target edges $d_{i,1},\dots,d_{i,r_i}$. A translate $g\cdot \tilde{e}_i$ crosses $m_*$ if and only if $g\cdot d_{i,j} = e_*$ for some $1 \le j \le r_i$. Since $\pi_1(G)$ acts without edge inversions and with trivial edge stabilizers, for each $(i,j)$ at most one $g \in \pi_1(G)$ satisfies $g\cdot d_{i,j} = e_*$, giving at most $\sum_i r_i < \infty$ source edges crossing $m_*$.

Let $K \subset \widetilde{G}$ be the finite subtree spanned by $\tilde{v}_0$ and the endpoints of all source edges whose $f$-images contain $m_*$. Because $\widetilde{G}$ is a tree, no edge outside $E(K)$ crosses $m_*$. For each $\delta \in \mathrm{Out}(K)$, the connected component $C_\delta$ of $\widetilde{G} \setminus K$ attached along $\delta$ satisfies $f(\delta \cup C_\delta) \subset \mathcal{T} \setminus \{m_*\}$, assigning a well-defined side ($\mathcal{T}^+$ or $\mathcal{T}^-$) to $\delta$. Because $\pi_1(G)$ acts freely on $\widetilde{G}$ and $K$ is finite, $h^m \cdot \tilde{v}_0$ leaves $K$ for $|m|$ sufficiently large, placing $h^m \cdot \tilde{v}_0 \in C_{\delta_+}$ with $f(h^m \cdot \tilde{v}_0) \in \mathcal{T}^+$ for $m \gg 0$ and $h^m \cdot \tilde{v}_0 \in C_{\delta_-}$ with $f(h^m \cdot \tilde{v}_0) \in \mathcal{T}^-$ for $m \ll 0$; hence both sides occur in $\mathrm{Out}(K)$.

On the other hand, let $\widetilde{C}$ be any lifted circuit line meeting $K$, entering via $\opp{\delta_1}$ and exiting via $\delta_2$ ($\delta_1,\delta_2 \in \mathrm{Out}(K)$), and let $\gamma \in \pi_1(G) \setminus \{1\}$ be its period-one deck translator. By hypothesis $\gamma$ fixes some vertex $y_{\gamma} \in V(\mathcal{T})$. Pick a vertex $\tilde{u} \in V(\widetilde{C})$ and let $\sigma = [y_{\gamma}, f(\tilde{u})] \subset \mathcal{T}$. Because $\sigma$ has finitely many edges, edge stabilizers are trivial, and $\gamma$ has infinite order, $\gamma^n \cdot \sigma = [y_{\gamma}, f(\gamma^n \cdot \tilde{u})]$ contains $m_*$ for only finitely many $n \in \Z$. For $n \gg 0$, $\gamma^n \cdot \tilde{u} \in C_{\delta_2}$ and $[y_{\gamma}, f(\gamma^n \cdot \tilde{u})]$ avoids $m_*$, while for $n \ll 0$, $\gamma^n \cdot \tilde{u} \in C_{\delta_1}$ and $[y_{\gamma}, f(\gamma^n \cdot \tilde{u})]$ also avoids $m_*$. Thus $\delta_1$ and $\delta_2$ both lie on the same side of $m_*$ as $y_{\gamma}$. Consequently no edge of $\Gamma(K)$ crosses between the nonempty $\mathcal{T}^+$-subset and the nonempty $\mathcal{T}^-$-subset of $\mathrm{Out}(K)$, contradicting connectedness of $\Gamma(K)$.
\end{proof}

Note that on a rank-one circle $G$ ($q = 1$), $\pi_1(G) \cong \Z$; if a nonempty circuit traverses the loop $m \ne 0$ times and its class acts elliptically on $\mathcal{T}$, then the $m$-th power of the generator fixes a vertex of $\mathcal{T}$, forcing the generator itself to fix a vertex of $\mathcal{T}$.

\subsection*{Two rank-preserving graph operations}
Between cleanups on a connected component $G$, we modify $(G,\mathcal{W})$ using two homotopy equivalences:

\begin{enumerate}
\item \emph{Endpoint changes.} Select a subset $M \subseteq \Sigma_G$ of \emph{moved} directions and, for each $a \in M$, choose a reduced path $s_a$ in $G$ from $o(a)$ to a new origin $o'(a) = t(s_a)$ composed exclusively of \emph{stationary} edges (edges $e$ with $e, \opp{e} \notin M$). Set $s_b = \varepsilon$ and $o'(b) = o(b)$ for $b \notin M$, and let $G'$ be the graph on $V(G)$ with the same edges and new origins $o'$. Mapping each oriented edge $x$ of $G$ to the path
\begin{equation}\label{eq:endpoint-map}
x \longmapsto s_x \, x' \, \opp{s_{\opp{x}}}
\end{equation}
in $G'$ (which is $x'$ itself on stationary edges) defines a homotopy equivalence $G \to G'$ whose homotopy inverse moves each $a' \in M$ back along $\opp{s_a}$ via $x' \mapsto \opp{s_x} \, x \, s_{\opp{x}}$. In any circuit of $\mathcal{W}$, if a stationary edge-path $k$ intervenes at a turn from $a = \opp{x}$ to $b = y$ ($x, y$ non-stationary or boundary edges), substituting~\eqref{eq:endpoint-map} replaces $x k y$ by $s_x \, x' \, (\opp{s_a} k s_b) \, y' \, \opp{s_{\opp{y}}}$, changing the intervening stationary gap from $k$ to $\red(\opp{s_a} k s_b)$. At every application below, we verify directly that $\red(\opp{s_a} k s_b)$ is obtained solely by erasing literal subwords of $k$ and that the resulting circuits remain nonempty and immersed.
\item \emph{Two-copy edge splits.} Let $p \in \Sigma_G$ be a direction at $v = o(p)$, and suppose $S \subseteq \mathrm{Out}_G(v) \setminus \{p,\opp{p}\}$ is a nonempty subset that is connected in $\Lk_G(v) \setminus \{p\}$, has no neighbors in $\Lk_G(v)$ outside $S \cup \{p\}$, and shares $c$ edges with $p$ in $\Lk_G(v)$, where $0 < c < n_p$. Form $G'$ by replacing $v$ with two vertices $v_1, v_2$: attach the directions of $S$ at $v_1$, attach $\mathrm{Out}_G(v) \setminus (S \cup \{p\})$ at $v_2$, and replace $\{p,\opp{p}\}$ by two copies $\{p_1,\opp{p_1}\}$ and $\{p_2,\opp{p_2}\}$ issuing from $o'(p_1) = v_1$ and $o'(p_2) = v_2$ to the common target $o'(\opp{p_1}) = o'(\opp{p_2}) = t(p)$ (taken to be $v_2$ when $p$ was a self-loop at $v$, as $\opp{p} \notin S$ stays at $v_2$). In every circuit of $\mathcal{W}$, replace an occurrence of $p$ preceded by $x$ with $p_1$ if $\opp{x} \in S$ and $p_2$ otherwise, and replace an occurrence of $\opp{p}$ followed by $y$ with $\opp{p_1}$ if $y \in S$ and $\opp{p_2}$ otherwise. (This rule is consistent even on a one-letter loop circuit $(p)$, where the adjacent direction $\opp{p} \notin S$ assigns $p_2$.) The new widths are $n_{p_1} = c$ and $n_{p_2} = n_p - c$; projecting $p_1,p_2 \mapsto p$ sends the updated circuits letter-for-letter onto the old immersed circuits, so immersion is preserved. Because $v_1 \ne v_2$, folding~\cite{Stallings1983} $p_1$ and $p_2$ together from their shared terminal vertex (equivalently, sliding $p_1$ over $\opp{p_2}$ to create an edge from $v_1$ to $v_2$ and contracting that edge) is a homotopy equivalence $G' \to G$.
\end{enumerate}

\section{Dyadic cycle potentials and polylogarithmic split bounds}\label{sec:splits}

Fix $r \ge 2$ and define the rank-dependent constants
\begin{equation}\label{eq:constants}
E = 3r - 3, \qquad D = 2E + 4, \qquad C = 16 D^{E+4}, \qquad \eta = \frac{1}{16 C \, 4^{E+1}}.
\end{equation}
Work within one constant-rank stretch on a connected component $G$ of rank $q \in [2,r]$, between strict rank drops or vertex separations into multiple components (recall from Lemma~\ref{lem:cleanup-factors}(1) that equal-rank hanging-tree removals during occupied restriction are homotopy equivalences and stay within the same stretch). Let $N \ge 1$ denote the total length of all circuits on $G$ at the start of the stretch; neither cleanup, two-copy splits, nor letter-erasing endpoint moves ever increase total circuit length.

Whenever a two-copy split is performed below, it acts on a graph with minimum vertex degree at least $3$ and at most $3q - 3 \le E$ edges, so immediately after the split there are at most $E + 1$ edges. Setting $d = \min(c, n_p - c) \ge 1$, we call the split \emph{balanced} if $d \ge \eta n_p$, and \emph{unbalanced} if $d < \eta n_p$. We enforce two structural rules throughout Section~\ref{sec:schedule}:
\begin{itemize}
\item[(R1)] Every unbalanced split ($d < \eta n_p$) satisfies the \emph{large-edge condition}: in the split graph $G'$ prior to any suppression, \emph{each} of the two split vertices $v_1, v_2$ is incident to at least one edge of width strictly exceeding $C d$.
\item[(R2)] Every endpoint change preserves or decreases each width and either moves selected directions $a \in M$ along stationary edges whose pre-move widths strictly exceed $n_a$, or else moves directions at a vertex $v$ once around a self-loop at $v$ (leaving all graph incidences unchanged).
\end{itemize}

\begin{lemma}[Logarithmic bound on unbalanced splits]\label{lem:scale}
Under rules~\textup{(R1)} and~\textup{(R2)}, the number of unbalanced splits within a stretch is $O_r(1 + \log_2 N)$.
\end{lemma}

\begin{proof}
For each dyadic threshold $t = 2^j$ with $1 \le t \le N$, let $G_t \subseteq G$ be the subgraph on $V(G)$ formed by all edges of current width at least $t$. Write $H_1,\dots,H_k$ for the connected components of $G_t$, $\beta_t = \sum_{i=1}^k \rk(H_i)$ for its total cycle rank, and $z_t = \#\{i : \rk(H_i) \ge 1\}$ for the number of cyclic components of $G_t$. Define
\[
B_t(G) = 2\beta_t - z_t = \sum_{\rk(H_i) \ge 1} \bigl(2\rk(H_i) - 1\bigr).
\]
Because $\beta_t \le \rk(G) = q \le r$ and $2\rk(H_i) - 1 \ge 1$ whenever $\rk(H_i) \ge 1$, the integer $B_t(G)$ satisfies $0 \le B_t(G) \le 2r - 1$.

Observe first how $B(H) = 2\beta(H) - z(H)$ behaves under elementary graph edits. Adding one edge to $H$ either joins two vertices in the same component $H_i$ (increasing $\rk(H_i)$ by~$1$, so $\Delta B \in \{+1,+2\}$) or merges two distinct components $H_i \ne H_j$ into a component of rank $\rk(H_i) + \rk(H_j)$ (giving $\Delta B = 0$ if at least one of $H_i,H_j$ is a tree, and $\Delta B = (2(\rk(H_i)+\rk(H_j))-1) - (2\rk(H_i)-1) - (2\rk(H_j)-1) = +1$ if both $H_i$ and $H_j$ contain cycles). Identifying two distinct vertices $v_1 \ne v_2$ of $H$ has the exact same effect on connected components and first Betti numbers as adding an edge between $v_1$ and $v_2$ and contracting it: thus $\Delta B \ge 0$ always, and $\Delta B \ge +1$ whenever \emph{both} $v_1$ and $v_2$ belong to cyclic components of $H$ (whether the same cyclic component or two different ones). Passing to the inverse operations, neither deleting an edge (or deleting an isolated vertex of width~$0$) nor separating a vertex can ever increase $B_t$.

We verify next that $B_t$ never increases under suppressions, rule-(R2) endpoint moves, or arbitrary two-copy splits:
\begin{itemize}
\item \emph{Suppression:} two edges merged at a valence-two vertex share a common width $m$, so either both lie below $t$ (leaving $\beta_t$ and $z_t$ unchanged) or both lie in $G_t$ and are replaced by one edge of width $m \ge t$ (a homeomorphism of $G_t$, leaving $B_t$ unchanged).
\item \emph{Endpoint moves under~\textup{(R2)}:} factor the move into~(a) changing endpoint incidences while temporarily retaining pre-move widths $n^{\mathrm{pre}}$, followed by~(b) lowering widths to their post-move values $n^{\mathrm{post}} \le n^{\mathrm{pre}}$. For a move once around a self-loop, step~(a) leaves $G_t(n^{\mathrm{pre}})$ literally unchanged. Otherwise, for every moved direction $a \in M$ that belongs to $G_t(n^{\mathrm{pre}})$ ($n^{\mathrm{pre}}_a \ge t$), every stationary edge $e$ on $s_a$ satisfies $n^{\mathrm{pre}}_e > n^{\mathrm{pre}}_a \ge t$, so the entire path $s_a$ lies inside $G_t(n^{\mathrm{pre}})$; sliding an endpoint of an edge of $G_t(n^{\mathrm{pre}})$ along a path within $G_t(n^{\mathrm{pre}})$ keeps that endpoint inside the same connected component of $G_t(n^{\mathrm{pre}})$ without changing $|V|$ or $|E|$ of any component, preserving $B_t$. Moved edges with $n^{\mathrm{pre}}_a < t$ do not appear in $G_t(n^{\mathrm{pre}})$ at all. Step~(b) then only deletes edges whose widths dropped below $t$, which cannot increase $B_t$.
\item \emph{Two-copy splits:} let $p$ (width $n_p$) split into $p_1$ (width $c$ at $v_1$) and $p_2$ (width $n_p - c$ at $v_2$). If both $c \ge t$ and $n_p - c \ge t$, then $n_p > t$, and folding $p_1, p_2$ in $G'_t$ from their shared terminal endpoint is a homotopy equivalence onto $G_t$, so $B_t(G') = B_t(G)$. If exactly one copy survives threshold $t$, then $n_p > t$, and identifying the distinct vertices $v_1$ and $v_2$ in $G'_t$ recovers $G_t$ identically (including when $p$ was a loop at $v$, whether the surviving copy in $G'_t$ is the loop $p_2$ at $v_2$ or the edge $p_1$ from $v_1$ to $v_2$); hence $B_t(G') \le B_t(G)$. If neither copy survives ($c < t$ and $n_p - c < t$), $G'_t$ is obtained from $G_t$ by deleting $p$ (if $n_p \ge t$) and separating $v$ into $v_1, v_2$, so again $B_t(G') \le B_t(G)$.
\end{itemize}

Now consider an unbalanced split ($d < \eta n_p$) satisfying~(R1), and choose the unique dyadic threshold $t = 2^j$ with $1 \le d < t \le 2d \le n_p \le N$. Because $\eta < 1/4$, the larger copy has width $n_p - d > (1-\eta)n_p > 3d > 2d \ge t$, whereas the smaller copy has width $d < t$; hence we are in the single-copy survival case where identifying $v_1$ and $v_2$ in $G'_t$ recovers $G_t$. In $G'$ (which has at most $E+1$ edges, and hence at most $2E+2$ directions in total), pick $i \in \{1,2\}$. By~(R1), some direction $a_0$ with $o(a_0) = v_i$ has width $w_0 = n_{a_0} > C d$. Inductively for $s = 0,1,\dots,E+1$, having traversed $a_s$ of width $w_s$ to $u_{s+1} = t(a_s)$, consider the return direction $\opp{a_s} \in \mathrm{Out}_{G'}(u_{s+1})$. By immersion, $\Lk_{G'}(u_{s+1})$ has no self-loop at $\opp{a_s}$, so all $w_s$ turns at $\opp{a_s}$ lead to directions in $\mathrm{Out}_{G'}(u_{s+1}) \setminus \{\opp{a_s}\}$, of which there are at most $(2E+2) - 1 < D$. By the pigeonhole principle, some direction $a_{s+1} \in \mathrm{Out}_{G'}(u_{s+1}) \setminus \{\opp{a_s}\}$ receives more than $w_s / D$ turns from $\opp{a_s}$ and therefore has width $w_{s+1} > w_s / D$. For every $0 \le s \le E+2$,
\[
w_s \ge \frac{w_0}{D^s} > \frac{C d}{D^{E+2}} = 16 D^2 d > 2d \ge t,
\]
so $a_0, a_1, \dots, a_{E+2}$ forms a non-backtracking walk of $E + 3$ edges entirely inside $G'_t$. Because $G'_t$ has at most $E + 1$ unoriented edges (and at most $2r - 1 \le E + 1$ non-isolated vertices), the vertex sequence $v_i = u_0, u_1, \dots, u_{E+2}$ must repeat a vertex; taking the first repetition $u_\alpha = u_\beta$ ($0 \le \alpha < \beta$) exhibits a simple non-backtracking closed cycle $a_\alpha \cdots a_{\beta-1}$ in $G'_t$ connected to $v_i$ by $a_0 \cdots a_{\alpha-1}$. Thus \emph{both} $v_1$ and $v_2$ lie in cyclic components of $G'_t$. Identifying $v_1$ and $v_2$ therefore strictly increases $B_t$, meaning $B_t(G') \le B_t(G) - 1$.

Summing $B_{2^j}(G) \in [0, 2r-1]$ over all $\lfloor \log_2 N\rfloor + 1$ dyadic scales $1 \le 2^j \le N$ yields a nonnegative integer potential bounded initially by $(2r-1)(\lfloor \log_2 N\rfloor + 1)$ that never increases during the stretch and drops by at least~$1$ at every unbalanced split.
\end{proof}

\begin{lemma}[Polylogarithmic bound on all splits, deletions, and suppressions]\label{lem:slots}
Under rules~\textup{(R1)} and~\textup{(R2)}, the total number of splits, edge deletions, and valence-two suppressions within a stretch (and across the run with $N$ replaced by the initial total length) is $O_r\bigl((1 + \log_2 N)^{E+1}\bigr)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:scale}, the stretch partitions into $O_r(1 + \log_2 N)$ intervals free of unbalanced splits. At the start of each interval there are at most $b = E + 1$ edges. Track each starting edge of the interval as the root of a binary lineage tree: a balanced split forks a live leaf of width $n_p$ into two child leaves of widths $c, n_p - c \le (1-\eta)n_p$; an edge deletion terminates its leaf; a single-vertex suppression merges two edges by retaining one lineage and terminating the other; and any leaves still alive at the end of the interval are closed at distinct final timestamps. Along every root-to-leaf path, widths never increase and drop by at least a factor $1-\eta$ at every fork; since widths at a fork and both child widths lie in $[1,N]$, every lineage tree has fork depth at most
\[
h = \Bigl\lfloor \frac{\ln N}{-\ln(1-\eta)} \Bigr\rfloor = O_r(1 + \log_2 N).
\]
Furthermore, at every timestamp at most $b = E + 1$ edges exist in the graph simultaneously, so any single lineage tree $T$ has at most $b$ simultaneously live leaves throughout its execution.

Let $f(b,h)$ be the maximum total number of vertices in a binary tree $T$ of fork depth at most $h$ whose forks and leaf closures occur at distinct timestamps with at most $b \ge 1$ simultaneously live leaves. Clearly $f(1,h) = 1$ (with one slot, no fork can occur) and $f(b,0) = 1$. For $b > 1$ and $h \ge 1$, if the root of $T$ forks at time $\tau_0$ into subtrees $T_L$ and $T_R$ of fork depth at most $h - 1$, let $\tau_L \ne \tau_R$ be the final leaf-closure timestamps of $T_L$ and $T_R$. By symmetry assume $\tau_L < \tau_R$. Throughout the entire lifespan $[\tau_0, \tau_L]$ of $T_L$, the sibling subtree $T_R$ possesses at least one live leaf, leaving at most $b - 1$ live slots available to $T_L$ even if forks in $T_L$ and $T_R$ interleave arbitrarily. Meanwhile $T_R$ uses at most $b$ slots. By induction on $h$,
\begin{equation}\label{eq:slot-recurrence}
f(b,h) \le 1 + f(b-1,h-1) + f(b,h-1) \le 2 \sum_{i=0}^{b-1} \binom{h}{i} - 1 = O_b\bigl((h+1)^{b-1}\bigr),
\end{equation}
where the closed form matches $f(1,h) = f(b,0) = 1$ and satisfies Pascal's identity $1 + (2\sum_{i=0}^{b-2}\binom{h-1}{i}-1) + (2\sum_{i=0}^{b-1}\binom{h-1}{i}-1) = 2\sum_{i=0}^{b-1}\binom{h}{i}-1$. Summing over the at most $E + 1$ starting edges per interval yields $O_r((1 + \log_2 N)^E)$ balanced splits, deletions, and suppressions per interval, and multiplying by the $O_r(1 + \log_2 N)$ intervals from Lemma~\ref{lem:scale} (and at most $2r - 1$ stretches globally by Lemma~\ref{lem:cleanup-factors}(2)) completes the proof.
\end{proof}

\section{Width tiers, path-compatible cuts, and whole-component moves}\label{sec:schedule}

We now specify how cuts and moves are scheduled on a cleaned connected component $G$ of rank $q \in [2,r]$.

\subsection*{Phases and width tiers}
Begin a \emph{phase} on a cleaned component $G$ ($|E(G)| \le 3q-3 \le E$, every local turn graph connected, minimum vertex degree at least $3$) by recording the initial phase width $m_e = n_e \ge 1$ of every edge $e \in E(G)$. Immediately terminate the phase (and perform full cleanup before starting the next phase) whenever a \emph{phase event} occurs after an operation:
\begin{enumerate}
\item a two-copy split;
\item loss of support ($n_e = 0$ for some edge $e$);
\item creation of a vertex of degree~$2$ requiring suppression;
\item disconnection of $\Lk_G(v)$ at some vertex $v$; or
\item a width halving $n_e \le m_e / 2$ for some edge $e$.
\end{enumerate}

Except for a final normal return on each terminal component, every phase terminates either with one of events~(1)--(4)---whose total number across the entire run is $O_r((1+\log_2 N)^{E+1})$ by Lemma~\ref{lem:slots} and Lemma~\ref{lem:cleanup-factors}(2)---or with event~(5) on a continuing edge without splits, deletions, suppressions, or separations. Because edge widths never increase and each of the $O_r((1+\log_2 N)^{E+1})$ edge lineages created during the run can halve from $\le N$ down to $\ge 1$ at most $\lfloor \log_2 N\rfloor$ times, the total number of phases is $O_r((1+\log_2 N)^{E+2})$ once we show that every move within a phase obeys~(R1) and~(R2) and that each phase executes only $O_r(1)$ moves.

At the start of a phase, order $E(G)$ by nondecreasing initial width $m_{e_1} \le m_{e_2} \le \cdots \le m_{e_{|E(G)|}}$ and partition $E(G)$ into \emph{tiers} $\Theta_1, \dots, \Theta_\tau$ ($\tau \le |E(G)| \le E$) by starting a new tier at $e_{j+1}$ whenever $m_{e_{j+1}} > 4 m_{e_j}$. As long as no phase event has occurred, every edge satisfies $\frac{1}{2} m_e < n_e \le m_e$. Consequently:
\begin{itemize}
\item if $e \in \Theta_i$ and $e' \in \Theta_{i'}$ with $i < i'$, then $m_{e'} > 4 m_e$, so $n_{e'} > \frac{1}{2} m_{e'} > 2 m_e \ge 2 n_e > n_e$ (higher tiers have strictly larger current width, by more than a factor of~$2$); and
\item if $e, e' \in \Theta_i$ belong to the same tier (at most $E$ edges), then $m_{e'} \le 4^{E-1} m_e$, so $n_{e'} / n_e < 2 \cdot 4^{E-1} < 2 \cdot 4^E$.
\end{itemize}

\subsection*{Path-compatible eligibility and the four phase-ending alternatives}
Let $A = \Theta_1 \sqcup \cdots \sqcup \Theta_k$ ($1 \le k \le \tau$) be an initial union of tiers, with complementary higher-tier edge set $T = E(G) \setminus A$, and write $\Sigma_A, \Sigma_T \subseteq \Sigma_G$ for their signed directions. Project each circuit $C \in \mathcal{W}$ to its cyclic subsequence of $\Sigma_A$-letters (omitting $C$ at level $A$ if it contains no $\Sigma_A$-letter). Each consecutive pair $xy$ in a retained cyclic $\Sigma_A$-subsequence defines an undirected $A$-turn between $a = \opp{x} \in \Sigma_A$ and $b = y \in \Sigma_A$, labeled in the reading from $a$ to $b$ by the full intervening reduced path $k \in \Sigma_T^*$ of $T$-letters in $C$ (and in the reverse reading from $b$ to $a$ by $\opp{k}$). Note that a single-direction loop turn $(a,a)$ is possible when $k \ne \varepsilon$. Assemble these $A$-turns with multiplicity into an undirected multigraph $\Gamma_A$ on the occupied directions of $\Sigma_A$.

A pair $(S, p)$ is \emph{eligible at level $A$} if:
\begin{enumerate}
\item $p \in \Sigma_A$, and $S \subseteq \Sigma_A \setminus \{p,\opp{p}\}$ is a nonempty subset connected in $\Gamma_A \setminus \{p\}$ such that every edge of $\Gamma_A$ touching $S$ either has both endpoints in $S$ or joins $S$ to $p$, with $c$ edges of the latter kind satisfying $0 < c < n_p$ (in particular, $S$ is necessarily a full connected component of $\Gamma_A \setminus \{p\}$ not containing $\opp{p}$); and
\item there exist reduced paths $s_a \in \Sigma_T^*$ on $T$ from $o(a)$ to $o(p)$ for every $a \in S \cup \{p\}$, with $s_p = \varepsilon$, such that for every reading of an $A$-turn touching $S$ from $a \in S \cup \{p\}$ to $b \in S \cup \{p\}$ with $T$-gap $k$,
\begin{equation}\label{eq:consistent}
k = \red\bigl(s_a \, \opp{s_b}\bigr).
\end{equation}
\end{enumerate}

Observe that~\eqref{eq:consistent} forbids any loop turn $(a,a)$ touching $S$, since $\red(s_a \opp{s_a}) = \varepsilon$ would force $k = \varepsilon$ and hence adjacent inverse letters $\opp{a} a$ in $C$, contradicting immersion. Because $S \cup \{p\}$ is connected by the turns touching $S$, reduced solutions $s_a$ to~\eqref{eq:consistent} with $s_p = \varepsilon$ are uniquely determined by propagating $s_b = \red(\opp{k} s_a)$ from $p$ along a spanning tree of those turns and checking~\eqref{eq:consistent} on all remaining turns touching $S$. At the top level $A = E(G)$ ($T = \varnothing$), all $T$-gaps are empty and $s_a = \varepsilon$ just demands $o(a) = o(p)$ for all $a \in S$; thus an eligible pair at $A = E(G)$ exists if and only if some cleaned local turn graph $\Lk_G(v)$ has a cut vertex $p$ (given a cut vertex $p$, $\Lk_G(v) \setminus \{p\}$ has at least two components and $\opp{p}$ lies in at most one of them, so any other component $S$ satisfies $0 < c < n_p$).

Whenever an eligible pivot $p \in \Sigma_A$ is chosen, we always select a shore $S$ \emph{minimizing $c$} among all sets $S$ such that $(S,p)$ is eligible at level $A$. We first perform \emph{normalization}: move all directions $a \in S$ along $s_a \in \Sigma_T^*$ to $o(p)$ (stationary edges include all of $T$, all edges of $A$ having neither end in $S$, and in particular the pivot edge). Because $S \subseteq \Sigma_A$ and every edge on $s_a$ belongs to $T$, rule~(R2) holds. By~\eqref{eq:consistent}, normalization replaces every $T$-gap touching $S$ by $\red(\opp{s_a} s_a \opp{s_b} s_b) = \varepsilon$ (erasing $k$ literally, with no backtracking since $a \ne b$), while leaving all other gaps and all $A$-widths unchanged. If normalization triggers a phase event, the phase ends immediately.

Otherwise, every $A$-turn touching $S$ now has empty $T$-gap, meaning that in the full graph $G$ all directions of $S$ issue from $o(p)$ and no turn in $\Lk_G(o(p))$ joins $S$ to any direction outside $S \cup \{p\}$ (not even to $\Sigma_T$). We then apply the first matching case among four alternatives:
\begin{enumerate}
\item \emph{Balanced split:} if $\min(c, n_p - c) \ge \eta n_p$, perform the two-copy split of $p$ along $S$, ending the phase.
\item \emph{Thin $S$-shore with a wide $S$-incidence:} if $c < \eta n_p$ (so $d = \min(c, n_p-c) = c$ as $\eta < 1/2$) and some $a \in S$ satisfies $n_a > C c$, perform the two-copy split of $p$ along $S$, ending the phase. On the $S$-vertex $v_1$, $a$ has width $n_a > C d$; on the complement vertex $v_2$, the copy $p_2$ has width $n_p - c > (1-\eta)n_p > \frac{1-\eta}{\eta} c > C d$ by~\eqref{eq:constants}. Thus~(R1) holds.
\item \emph{Near-full $S$-shore around a loop:} if $n_p - c < \eta n_p$ and $p$ is a self-loop ($o(p) = t(p)$), move every $a \in S$ once along the stationary loop $p$ ($s'_a = p$ for $a \in S$). Rule~(R2) holds because $p$ is a loop. Viewing maximal $\{p,\opp{p}\}$-runs in the circuits as stationary gaps between non-$\{p,\opp{p}\}$ directions $(a,b)$: internal turns $a,b \in S$ with empty gap stay empty ($\red(\opp{p} p) = \varepsilon$), and no nonempty run $p^m$ or $\opp{p}^m$ ($m \ge 1$) can have both ends in $S$ because one of its ends would form a turn $(\opp{p}, b)$ or $(a, \opp{p})$ between $S$ and $\opp{p} \notin S \cup \{p\}$. A one-ended gap with $a \in S, b \notin S$ begins with the turn $(a,p)$ and thus equals $p^m$ ($m \ge 1$), which becomes $\red(\opp{p} p^m) = p^{m-1}$ (joining $a \in S$ to $b \notin S \cup \{p,\opp{p}\}$ without backtracking if $m = 1$); symmetrically $a \notin S, b \in S$ has gap $\opp{p}^m \mapsto \opp{p}^{m-1}$. Each of the $c$ turns between $S$ and $p$ lies at the $S$-end of a unique maximal $\{p,\opp{p}\}$-run, so exactly $c$ occurrences of $p^{\pm 1}$ are erased, preserving immersion and reducing the width of $p$ to
\[
n'_p = n_p - c < \eta n_p \le \eta m_p < \tfrac{1}{2} m_p,
\]
which triggers a halving event and ends the phase.
\item \emph{Near-full $S$-shore at a non-loop:} if $n_p - c < \eta n_p$ (so $d = n_p - c$) and $p$ is not a loop ($o(p) \ne t(p)$), perform the two-copy split of $p$ along $S$, ending the phase. On $v_1$, the copy $p_1$ has width $c > (1-\eta)n_p > C(n_p - c) = C d$. On $v_2$, we claim that $v_2$ must be incident to at least one $T$-direction $t_0 \in \Sigma_T$. Suppose to the contrary that $\mathrm{Out}_G(o(p)) \cap \Sigma_T = \varnothing$. Because $T$-edges were stationary during normalization, no nonconstant reduced $T$-path could have terminated at $o(p)$, meaning $s_a = \varepsilon$ for all $a \in S$ and normalization did nothing at all. Moreover $\mathrm{Out}_G(o(p)) \subseteq \Sigma_A$, and because $\Lk_G(o(p))$ is connected and $p$ has $n_p - c > 0$ turns outside $S$, $\Lk_G(o(p)) \setminus \{p\}$ has at least one connected component $S' \subseteq \mathrm{Out}_G(o(p)) \setminus (S \cup \{p\})$. Since $p$ is a non-loop, $\opp{p} \notin \mathrm{Out}_G(o(p))$, so $\opp{p} \notin S'$; every turn touching $S'$ in $\Gamma_A$ is already a local turn at $o(p)$ with empty $T$-gap, and $S'$ has $0 < c' \le n_p - c < \eta n_p < c$ turns to $p$. Thus $(S',p)$ was already eligible at level $A$ before normalization with $c' < c$, contradicting the choice of $S$ minimizing $c$ for $p$. Hence some $t_0 \in \mathrm{Out}_G(o(p)) \cap \Sigma_T$ exists, stays on $v_2$ (as $S \subseteq \Sigma_A$), and satisfies $n_{t_0} > n_p > \eta^{-1}(n_p - c) > C d$, verifying~(R1).
\end{enumerate}

\subsection*{Whole-component moves across higher tiers}
Whenever none of Alternatives~1--4 applies, the normalized pair $(S,p)$ satisfies
\begin{equation}\label{eq:small}
0 < c < \eta n_p \qquad \text{and} \qquad n_a \le C c \quad \text{for every } a \in S.
\end{equation}
Because $C\eta = (16 \cdot 4^{E+1})^{-1} < (2 \cdot 4^E)^{-1}$, every $a \in S$ satisfies $n_a / n_p < (2 \cdot 4^E)^{-1}$ and therefore belongs to a tier \emph{strictly below} the tier of $p$.

Write $A = B \sqcup H$, where $H = \Theta_k$ is the highest tier in $A$ and $B = \Theta_1 \sqcup \cdots \sqcup \Theta_{k-1}$. Suppose $p \in \Sigma_H$ (as our schedule below guarantees; in particular $B \ne \varnothing$ because $\varnothing \ne S \subseteq \Sigma_B$). Project the circuits to $\Sigma_B$, whose turns now carry reduced gaps in $(\Sigma_H \cup \Sigma_T)^*$, and define an undirected graph $J$ on $\Sigma_B$ by joining the endpoints of those $B$-turns whose $(H \cup T)$-gap contains \emph{no} $\Sigma_H$-letter (that is, lies in $\Sigma_T^*$). Two $\Sigma_B$-letters have no $\Sigma_H$-letter between them if and only if they are consecutive in the $\Sigma_A$-projection; hence $S$ is internally connected in $J$ and has no edges in $J$ to $\Sigma_B \setminus S$ (since its only external neighbor in $\Gamma_A$ is $p \in \Sigma_H$). Thus $S$ is an entire connected component of $J$, and after normalization every edge of $J$ on $S$ has empty gap $\varepsilon$.

Now inspect all remaining $B$-turns touching $S$ (those whose $(H \cup T)$-gaps contain at least one $\Sigma_H$-letter; at least one exists because $c > 0$). Read each such gap outwards from its $S$-endpoint---including \emph{both} $K$ and $\opp{K}$ when a gap $K$ has both endpoints in $S$. Because normalization erased the initial $T$-segment at every $S$-end and every first $\Sigma_H$-letter encountered from $S$ is an external $\Gamma_A$-neighbor of $S$, every outward reading begins with $p \in \Sigma_H$. Let $v \in (\Sigma_H \cup \Sigma_T)^+$ be the longest common prefix of all these outward readings, truncated immediately after its last $\Sigma_H$-letter; since all readings start with $p \in \Sigma_H$, $v$ is nonempty, begins with $p$, and ends in $\Sigma_H$.

Perform the \emph{component move}: slide every $a \in S$ along the common path $v$. Because $S \subseteq \Sigma_B$ and $v \in (\Sigma_H \cup \Sigma_T)^+$, every crossed edge lies in a strictly higher tier than every moved edge, obeying~(R2). Empty internal $J$-gaps on $S$ become $\red(\opp{v} v) = \varepsilon$. A one-ended gap $K = v M$ ($a \in S, b \in \Sigma_B \setminus S$) loses its prefix $v$ to become $M$ (if $M = \varepsilon$, $a \in S$ meets $b \notin S$ with $a \ne b$; if $M \ne \varepsilon$, $\Sigma_B \cap (\Sigma_H \cup \Sigma_T) = \varnothing$ prevents cancellation at $a$). For a two-ended non-$J$ gap $K$ ($a, b \in S$), both $K$ and $\opp{K}$ start with $v$, so $K$ has prefix $v$ and suffix $\opp{v}$. We claim $|K| \ge 2|v| + 1$:
\begin{itemize}
\item if $|K| = 2|v|$, then $K = v \opp{v}$ contains an adjacent inverse pair at its midpoint, contradicting that $K$ is freely reduced;
\item if $|K| < 2|v|$, then the overlap $w = K[|K|-|v|+1 .. |v|]$ of length $\ell = 2|v| - |K| \ge 1$ satisfies $w[j] = (\opp{v})[j] = \opp{v[|v|+1-j]} = \opp{w[\ell+1-j]}$, meaning $w = \opp{w}$ as a nonempty reduced word---impossible for odd $\ell$ because the middle letter cannot equal its own inverse, and impossible for even $\ell$ because the middle two letters would be inverses.
\end{itemize}
Hence $K = v M \opp{v}$ literally with a \emph{nonempty} reduced middle $M \in (\Sigma_H \cup \Sigma_T)^+$, and the component move trims $K$ to $\red(\opp{v} K v) = M$ without emptying it or creating any reversal. Check for a phase event after the move.

\begin{example}[Two compressed circuits with large widths in rank three]\label{ex:wide}
At $r = 3$,~\eqref{eq:constants} gives $E = 6$, $D = 16$, $C = 2^{44}$, and $1/\eta = 2^{62}$. Set $N_0 = 2^{128}$ and consider on $R_3$ the immersed circuit
\[
C_m = x^m \, y \, z^{N_0} \, y^{N_0} \, z \, \opp{y} \qquad (n_x = m,\ n_y = N_0 + 2,\ n_z = N_0 + 1).
\]
For both $m = N_0$ and $m = 2$, the shore $S = \{x, \opp{x}\}$ has $c = 2$ turns to the pivot $p = y$ and no other external turns, with $c / n_y < 2^{-127} \ll \eta$. When $m = N_0$, all three edges lie in a single tier and $n_x = 2^{128} > 2^{45} = C c$, so Alternative~2 splits $y$ to produce a connecting edge of width~$2$; at dyadic threshold $t = 4$, the $x$-loop separates from the $\{y,z\}$-bouquet and $B_4$ drops strictly from $5$ to $4$. When $m = 2$, $x$ lies alone in the lower tier $\Theta_1$ ($n_x = 2 \le C c$), so~\eqref{eq:small} applies at $A = \Theta_1 \sqcup \Theta_2$: the two outward readings from $S$ of the non-$J$ gap $y z^{N_0} y^{N_0} z \opp{y}$ begin with $y z$ and $y \opp{z}$, yielding common $\Theta_2$-truncated prefix $v = y$, and the component move slides $S$ over $y$ to leave the nonempty middle $z^{N_0} y^{N_0} z$. In contrast, for $m=1$ the $x$-directions are no longer connected away from $y$. Either singleton has just one turn to $y$.
\end{example}

\begin{lemma}[No repeated component move without a merger]\label{lem:merge}
While normalizations at pivots in $\Sigma_H$ and component moves are repeated at a fixed level $A = B \sqcup H$ within one phase, no connected component of $J$ can perform two component moves without an intervening merger of components of $J$ (or a phase event).
\end{lemma}

\begin{proof}
In a continuing iteration, normalizing a component of $J$ at a pivot in $\Sigma_H$ slides $\Sigma_B$-ends solely along $\Sigma_T$-paths; because $\Sigma_T \cap \Sigma_H = \varnothing$, multiplying $(H \cup T)$-gaps on the left and right by $\Sigma_T^*$ cannot introduce or cancel any $\Sigma_H$-letter, leaving $E(J)$ unchanged. A component move leaves existing $J$-edges in $J$ and can add new edges to $J$ when one-ended or two-ended gaps lose all their $\Sigma_H$-letters. Thus the partition of $\Sigma_B$ into connected components of $J$ only coarsens; between two mergers of components of $J$, the component vertex sets of $J$ stay fixed.

Suppose a component $S_1$ of $J$ performs a component move along $v_1$, and neither a phase event nor a merger of components of $J$ occurs. Immediately before $S_1$ moved, its edges in $J$ all had empty gap $\varepsilon$ and connected $S_1$, containing a spanning tree $\mathcal{T}_{S_1}$ on $S_1$ of empty $(H \cup T)$-gaps. The move preserves these empty gaps, and moves on disjoint components leave both ends alone. Thus every edge of $\mathcal{T}_{S_1}$ retains empty gap $\varepsilon$ until a merger or phase event. Consequently, in any future eligibility test~\eqref{eq:consistent} for $(S_1, q)$ with any pivot $q \in \Sigma_H$ ($s_q = \varepsilon$), propagation along $\mathcal{T}_{S_1}$ forces all $s_a$ ($a \in S_1$) to equal a single common path $s_* \in \Sigma_T^*$.

Now distinguish two cases right after $S_1$'s move along $v_1$:
\begin{itemize}
\item \emph{Case~1:} some former non-$J$ gap touching $S_1$ lost all its $\Sigma_H$-letters when $v_1$ was trimmed. Because no merger of components of $J$ occurred, that gap cannot join $S_1$ to another component $S_2 \ne S_1$; hence both of its endpoints $a_0, b_0$ lie in $S_1$. By the two-ended nonempty-middle property proved above, its post-move gap $M$ is nonempty and now contains no $\Sigma_H$-letter, so $M \in \Sigma_T^+$. This internal $A$-turn $(a_0,b_0)$ of $S_1$ is untouched by moves of other components $S_2 \ne S_1$, and~\eqref{eq:consistent} would require $M = \red(s_{a_0} \opp{s_{b_0}}) = \red(s_* \opp{s_*}) = \varepsilon$, a contradiction.
\item \emph{Case~2:} every former non-$J$ gap touching $S_1$ still contains at least one $\Sigma_H$-letter after $S_1$'s move. For each outward reading of these gaps from $S_1$, record its initial $\Sigma_T^*$-segment followed by its first $\Sigma_H$-letter as a pair $(u_1, h_1) \in \Sigma_T^* \times \Sigma_H$. Note that for a two-ended gap $K_{\mathrm{old}} = v_1 M \opp{v_1}$ where $M$ still contains an $\Sigma_H$-letter, the first $\Sigma_H$-letter and preceding $\Sigma_T^*$-segment of $M$ coincide literally with those of $M \opp{v_1}$ (and likewise for $\opp{M}$ and $\opp{M}\,\opp{v_1}$). Therefore, if all these post-move pairs $(u_1, h_1)$ coincided with a single $(u_*, h_*)$, every pre-move outward reading would have begun with $v_1 u_* h_*$ (ending in $h_* \in \Sigma_H$), contradicting maximality of $v_1$. Subsequent normalizations on other components $S_2 \ne S_1$ multiply one-ended gaps from $S_1$ to $S_2$ on the $S_2$-end by $\Sigma_T^*$-words (which cannot cross the last $\Sigma_H$-letter), and component moves on $S_2$ remove a literal suffix at the $S_2$-end; as long as no merger occurs, at least one $\Sigma_H$-letter remains in every such gap, leaving its initial pair $(u_1, h_1)$ at the $S_1$-end literally intact. Yet eligibility of $(S_1, q)$ ($q \in \Sigma_H$) at level $A$ would require every first $\Sigma_H$-letter leaving $S_1$ to equal $q$ and every preceding $\Sigma_T^*$-gap to equal $\red(s_a \opp{s_q}) = s_*$, forcing all $(u_1, h_1)$ to equal $(s_*, q)$, a contradiction.
\end{itemize}
In both cases, $S_1$ cannot be eligible with any pivot in $\Sigma_H$ prior to a merger or phase event.
\end{proof}

\subsection*{Recursive tier schedule}

\begin{proposition}[Polylogarithmic operation count]\label{prop:schedule-bound}
Define $\mathsf{Settle}(k)$ ($0 \le k \le \tau$) within a phase on $A = \Theta_1 \sqcup \cdots \sqcup \Theta_k$ as follows: $\mathsf{Settle}(0)$ returns immediately; for $k \ge 1$, $\mathsf{Settle}(k)$ first invokes $\mathsf{Settle}(k-1)$ (aborting the phase on any phase event) and then repeats:
\begin{enumerate}
\item if no eligible pair exists at level $A$, return to the caller;
\item otherwise select an eligible pivot $p \in \Sigma_A$ and a $c$-minimizing eligible shore $S$ for $p$, normalize $(S,p)$ (aborting on a phase event), and if any of Alternatives~1--4 applies, execute it (ending the phase);
\item otherwise~\eqref{eq:small} holds with $p \in \Sigma_H$ ($H = \Theta_k$) and $S$ a full component of $J$: execute the component move on $S$ (aborting on a phase event) and loop directly back to step~(1) \emph{without} re-invoking $\mathsf{Settle}(k-1)$.
\end{enumerate}
Calling $\mathsf{Settle}(\tau)$ in each phase obeys rules~\textup{(R1)} and~\textup{(R2)}, executes at most $O_r(1)$ graph operations per phase and $O_r((1+\log_2 N)^{E+2})$ graph operations in total across the run, and terminates on every remaining rank-$q \ge 2$ component in a state satisfying the hypotheses of Lemma~\ref{lem:stop}.
\end{proposition}

\begin{proof}
Write $A = B \sqcup H$ with $H = \Theta_k$ and $B = \Theta_1 \sqcup \cdots \sqcup \Theta_{k-1}$. When $\mathsf{Settle}(k-1)$ returns without a phase event, no eligible pair exists at level $B$. We verify inductively across iterations of steps~(1)--(3) at level $A$ that no eligible pair exists at level $B$, which simultaneously justifies $p \in \Sigma_H$ whenever step~(3) is reached:
\begin{itemize}
\item Suppose $(S,p)$ reaches~\eqref{eq:small}. As shown after~\eqref{eq:small}, $S$ lies in tiers strictly below $p$. If $p$ belonged to $\Sigma_B$, then $S \subseteq \Sigma_B$ as well; prior to normalizing $(S,p)$, every $A$-turn touching $S$ had its other endpoint in $S \cup \{p\} \subseteq \Sigma_B$ and carried a gap in $\Sigma_T^* \subseteq (\Sigma_H \cup \Sigma_T)^*$, so those exact turns and paths $s_a$ already witnessed eligibility of $(S,p)$ at level $B$, contradicting the absence of eligible pairs at $B$. Thus $p \in \Sigma_H$ and $S$ is a whole component of $J$.
\item Normalization at $p \in \Sigma_H$ followed by the component move on $S \subseteq \Sigma_B$ slides $\Sigma_B$-directions along combined reduced paths $u_a \in (\Sigma_H \cup \Sigma_T)^*$ ($a \in \Sigma_B$), leaving the $\Sigma_B$-subsequences and turn counts unchanged and replacing each $(H \cup T)$-gap $k_{ab}$ at level $B$ by $k'_{ab} = \red(\opp{u_a} k_{ab} u_b)$. For any lower-level candidate $(S', q)$ ($q \in \Sigma_B$), reduced solutions of~\eqref{eq:consistent} over $\Sigma_H \cup \Sigma_T$ transport bijectively between the pre-move and post-move states via
\begin{equation}\label{eq:transport}
s'_a = \red\bigl(\opp{u_a} \, s_a \, u_q\bigr) \qquad (a \in S' \cup \{q\}).
\end{equation}
Hence level $B$ remains free of eligible pairs after step~(3), so no new call to $\mathsf{Settle}(k-1)$ is needed.
\end{itemize}

Because $J$ has at most $|\Sigma_B| \le 2E$ vertices, at most $2E - 1$ mergers of components of $J$ can occur at level $A$, and by Lemma~\ref{lem:merge} at most $2E$ component moves can occur between consecutive mergers. Thus each level $k \in \{1,\dots,\tau\}$ is entered at most once per phase and performs at most $4E^2+2E$ component moves (including the merger steps), each preceded by at most one normalization, before returning or ending the phase, giving $O(E^3) = O_r(1)$ operations per phase. Across $O_r((1+\log_2 N)^{E+2})$ phases (Lemma~\ref{lem:slots} plus edge halvings), the total number of graph operations is $O_r((1+\log_2 N)^{E+2})$. When $\mathsf{Settle}(\tau)$ returns normally without ending the phase, no eligible pair exists at $A = E(G)$, so every local turn graph $\Lk_G(v)$ is connected without cut vertices and Lemma~\ref{lem:stop} applies.
\end{proof}

\section{Surviving letters and grammar resets within a constant-rank stretch}\label{sec:reset}

We next show how to execute a stretch of $O_r((1+\log_2 N)^{E+2})$ graph operations on compressed SLPs without compounding polynomial size growth from step to step.

\subsection*{Executing a single compressed graph step}
Suppose the current circuits $\mathcal{W} = (W_1,\dots,W_{t_0})$ on $G$ ($|E(G)| \le E+1$) are given by a shared binary SLP $\mathcal{G}_{\mathrm{cur}}$ of bit size $s_{\mathrm{cur}}$. One graph step and its subsequent cleanup cost deterministic bit time polynomial in $s_{\mathrm{cur}}$:
\begin{itemize}
\item \emph{Projected turn and gap extraction:} for any subset $A \subseteq E(G)$, prune unreachable rules, remove empty expansions, give terminal roots their own rules, and compute in one bottom-up pass for each nonterminal $X$ the binary count $c_A(X)$ of $\Sigma_A$-letters in $W(X)$ together with (when $c_A(X) > 0$) the first and last $\Sigma_A$-letters of $W(X)$, their $1$-based binary offsets $p_1(X), p_2(X)$, and composition-system slices for the outer $\Sigma_{E\setminus A}^*$-margins $W(X)[1..p_1(X)-1]$ and $W(X)[p_2(X)+1..|W(X)|]$. At each binary rule $X \to Y Z$ with $c_A(Y) > 0$ and $c_A(Z) > 0$, exactly one internal $A$-turn $(\opp{\mathrm{last}_A(Y)}, \mathrm{first}_A(Z))$ is formed across the boundary with gap $W(Y)[p_2(Y)+1..|W(Y)|] \cdot W(Z)[1..p_1(Z)-1]$, whose total weight across $\mathcal{W}$ is computed by propagating occurrence multiplicities top-down from the roots. Each root $o_\ell$ with $c_A(o_\ell) > 0$ contributes one additional wraparound turn $(\opp{\mathrm{last}_A(o_\ell)}, \mathrm{first}_A(o_\ell))$ of weight~$1$ with gap $W(o_\ell)[p_2(o_\ell)+1..|W(o_\ell)|] \cdot W(o_\ell)[1..p_1(o_\ell)-1]$. Converting these at most $m + t_0$ gap slices to binary SLPs by Proposition~\ref{prop:slp-toolkit}(2) supplies all width counts, local turn graphs, spanning-tree path checks~\eqref{eq:consistent} across the $\le 2(E+1)$ components of $\Gamma_A \setminus \{p\}$, and outward $\LCP$ prefix queries in deterministic time $\mathrm{poly}_r(s_{\mathrm{cur}})$.
\item \emph{Graph edits on $\mathcal{G}_{\mathrm{cur}}$:} suppression deletes one edge of each valence-two pair from $\mathcal{G}_{\mathrm{cur}}$; endpoint changes substitute the forward path $x \mapsto s_x \, x^{\prime}\,\opp{s_{\opp{x}}}$ from~\eqref{eq:endpoint-map} at the terminal rules and apply compressed cyclic reduction (Proposition~\ref{prop:slp-toolkit}(4)). For a two-copy split of $p$ into $p_1, p_2$ along $S$, remove empty productions so every active symbol $X$ has nonempty expansion with known $\mathrm{first}(X), \mathrm{last}(X) \in \Sigma_G$, and create $O_r(1)$ context-indexed copies $X^{(\alpha,\beta)}$ for $(\alpha,\beta) \in \Sigma_G^2$ representing the immediately preceding and following letters: on a single-letter rule $X \to x$, emit $p_1$ (respectively $p_2$) if $x = p$ and $\opp{\alpha} \in S$ (respectively $\opp{\alpha} \notin S$), emit $\opp{p_1}$ (respectively $\opp{p_2}$) if $x = \opp{p}$ and $\beta \in S$ (respectively $\beta \notin S$), and emit $x$ otherwise; on a binary rule $X \to Y Z$, set
\begin{equation}\label{eq:split-grammar}
X^{(\alpha,\beta)} \longrightarrow Y^{(\alpha,\ \mathrm{first}(Z))} \, Z^{(\mathrm{last}(Y),\ \beta)},
\end{equation}
taking $o_\ell^{(\mathrm{last}(o_\ell),\ \mathrm{first}(o_\ell))}$ as the new root for each circuit $o_\ell$.
\end{itemize}
The paths inserted are shared bottom rules over the new alphabet. The backward map is used only for the marking. In Example~\ref{ex:wide} with $m=2$, the forward map sends $x$ to $y x'\opp{y}$, so cyclic reduction removes the two boundary $y$-letters. Fix an order for every choice, including ties between pivots. The logarithm of one plus the total initial length is $O(1+\|\mathcal G\|)$ since there are explicitly listed roots, each of expanded length at most $2^m$.

\subsection*{Surviving letters and resets}
Fix a \emph{stretch}: freeze the cleaned connected graph $G_0$ ($\rk(G_0) = q \in [2,r]$) and its nonempty immersed circuits $\mathcal{W}_0 = (W_{0,1},\dots,W_{0,t_0})$ over $\Sigma_{G_0}$ at the start of the stretch, given by a shared binary SLP $\mathcal{G}_0$ of bit size $s_0$. The stretch continues as long as the cleaned graph remains connected of rank $q$---explicitly including equal-rank hanging-tree deletions during occupied restriction---and ends only at a strict rank drop or a vertex separation into multiple components.

\begin{lemma}[Surviving letters and literal turn intervals]\label{lem:letters}
At every stage $(G,\mathcal{W})$ within the stretch, there exist a homotopy equivalence $\Phi \colon G \to G_0$ preserving the free homotopy class of each circuit, a direction map $\lambda \colon \Sigma_G \to \Sigma_{G_0}$ satisfying $\lambda(\opp{x}) = \opp{\lambda(x)}$, and for each $x \in \Sigma_G$ a reduced path $P_x$ in $G_0$ from $\Phi(o(x))$ to $o(\lambda(x))$ such that:
\begin{enumerate}
\item in the reduced path groupoid of $G_0$, every direction $x \in \Sigma_G$ satisfies
\begin{equation}\label{eq:mark}
\Phi(x) = \red\bigl(P_x \, \lambda(x) \, \opp{P_{\opp{x}}}\bigr);
\end{equation}
\item the occurrences of letters in each current circuit $W_\ell \in \mathcal{W}$ select distinct occurrences of their $\lambda$-images in $W_{0,\ell}$ in the same cyclic order, and at every actual turn $(a,b) = (\opp{x},y)$ occurring in $\mathcal{W}$, the literal contiguous substring of $W_{0,\ell}$ strictly between those two selected occurrences (up to the next cyclic lap when $|W_\ell| = 1$) depends only on $(a,b)$ and equals
\begin{equation}\label{eq:interval}
R_{ab} = \red\bigl(\opp{P_a} \, P_b\bigr).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Initially $G = G_0$, $\Phi = \mathrm{id}_{G_0}$, $\lambda = \mathrm{id}_{\Sigma_{G_0}}$, and $P_x = \varepsilon$, where both~\eqref{eq:mark} and~\eqref{eq:interval} hold trivially. Suppose~\eqref{eq:mark}--\eqref{eq:interval} hold on $(G,\mathcal{W})$ and one operation produces $(G',\mathcal{W}')$. For each elementary operation, we specify a backward homotopy equivalence $\Psi \colon G' \to G$ sending each new direction $x \in \Sigma_{G'}$ to a path $K_x \, x_* \, \opp{K_{\opp{x}}}$ in $G$, where $x_* \in \Sigma_G$ is the retained representative direction ($(\opp{x})_* = \opp{x_*}$) and $K_x$ is a reduced path in $G$ from $\Psi(o_{G'}(x))$ to $o_G(x_*)$, such that at every new turn $(a,b) = (\opp{x},y)$ in $\mathcal{W}'$ the literal string of old $G$-letters strictly between the selected occurrences of $x_*$ and $y_*$ in $\mathcal{W}$ equals $I_{ab} = \red(\opp{K_a} K_b)$:
\begin{itemize}
\item \emph{Two-copy split or equal-rank occupied restriction:} take $x_*$ to be the unsplit edge (or the included edge of the occupied core) and $K_x = \varepsilon$; no old letter was deleted between consecutive occurrences, matching $I_{ab} = \varepsilon$.
\item \emph{Valence-two suppression:} when a chain of edges is merged into $x$, select one representative edge $x_*$ in the chain (reversing orientation on $\opp{x}$) and let $K_x$ and $\opp{K_{\opp{x}}}$ be the reduced prefix and suffix subchains of the expanded chain around $x_*$; at any turn $(a,b)$, the concatenated chain ends $\opp{K_a} K_b$ form the exact literal chain piece deleted between $\opp{a_*}$ and $b_*$ (already reduced because the old circuit was immersed).
\item \emph{Normalization:} for moved ends $a \in S$, the backward map slides $a'$ back along $K_a = \opp{s_a}$ (and $K_b = \varepsilon$ for $b \notin S$). Every $A$-turn touching $S$ had its old $T$-gap $k = \red(s_a \opp{s_b}) = \red(\opp{K_a} K_b)$ erased to $\varepsilon$, while turns disjoint from $S$ lost nothing ($I_{ab} = \varepsilon = \red(\opp{K_a} K_b)$).
\item \emph{Component move (or Alternative~3 loop move):} for moved ends $a \in S$, take $K_a = \opp{v}$ (with $v = p$ in Alternative~3) and $K_b = \varepsilon$ for $b \notin S$. At a new turn $(a,b)$ in $G'$: if $a \in S, b \notin S$, $v = \opp{K_a} K_b$ was erased leaving $S$; if $a \notin S, b \in S$, $\opp{v} = \opp{K_a} K_b$ was erased entering $S$; if $a,b \notin S$, nothing was erased ($I_{ab} = \varepsilon$); and if $a,b \in S$, then $(a,b)$ \emph{must} have been an already-empty internal turn prior to the move---because, as proved in Section~\ref{sec:schedule}, no formerly nonempty two-ended gap on $S$ can ever become empty after trimming $v$ from both ends. Hence nothing was erased between $a$ and $b$, matching $\red(\opp{K_a} K_b) = \red(v \opp{v}) = \varepsilon$.
\end{itemize}

Now set $\Phi' = \Phi \circ \Psi \colon G' \to G_0$, $\lambda'(x) = \lambda(x_*)$, and $P'_x = \red(\Phi(K_x) P_{x_*})$. In the reduced path groupoid of $G_0$,
\begin{align*}
\Phi'(x) &= \red\bigl(\Phi(K_x)\,\Phi(x_*)\,\opp{\Phi(K_{\opp{x}})}\bigr) \\
&= \red\bigl(\Phi(K_x)\,P_{x_*}\,\lambda(x_*)\,\opp{P_{\opp{x_*}}}\,\opp{\Phi(K_{\opp{x}})}\bigr)
 = \red\bigl(P'_x\,\lambda'(x)\,\opp{P'_{\opp{x}}}\bigr),
\end{align*}
preserving~\eqref{eq:mark} even when the product $P'_x \lambda'(x) \opp{P'_{\opp{x}}}$ involves internal free cancellation. At any new turn $(a,b)$ in $\mathcal{W}'$, if $I_{ab} = \varepsilon$, then $K_a = K_b$ (both are reduced paths in $G$ from $\Psi(o_{G'}(a)) = \Psi(o_{G'}(b))$ with $\red(\opp{K_a} K_b) = \varepsilon$), so $\red(\opp{P'_a} P'_b) = \red(\opp{P_{a_*}} P_{b_*}) = R_{a_* b_*}$. If $I_{ab} = z_1 \cdots z_m$ ($m \ge 1$), then in the old circuit $x_* z_1 \cdots z_m y_*$ occurs contiguously, so the literal substring of $W_{0,\ell}$ strictly between the $\lambda'(x)$-occurrence and the $\lambda'(y)$-occurrence is
\[
R'_{ab} = R_{a_*, z_1} \, \lambda(z_1) \, R_{\opp{z_1}, z_2} \, \cdots \, \lambda(z_m) \, R_{\opp{z_m}, b_*},
\]
which is already freely reduced as a contiguous subword of length at most $|W_{0,\ell}| - 1$ of the cyclically reduced circuit $W_{0,\ell}$. Meanwhile, in the path groupoid of $G_0$, $\opp{\Phi(K_a)}\Phi(K_b) \equiv \Phi(z_1)\cdots \Phi(z_m)$, so substituting~\eqref{eq:mark} and~\eqref{eq:interval} telescopes $\opp{P'_a} P'_b \equiv \opp{P_{a_*}}\Phi(z_1)\cdots\Phi(z_m) P_{b_*}$ directly to $R'_{ab}$, giving $\red(\opp{P'_a} P'_b) = R'_{ab}$. Finally, replacing any current circuit $W'_\ell$ by a cyclic shift of itself leaves the cyclic order of selected occurrences and all turn equations~\eqref{eq:interval} invariant.
\end{proof}

\begin{proposition}[Stretch grammar reset]\label{prop:reset}
Assume that for every fixed rank $q \in [2,r]$, any shared binary SLP encoding a free basis of $F_q$ can be inverted in deterministic polynomial bit time. Then within a constant-rank stretch starting from frozen cleaned data $(G_0,\mathcal{W}_0)$ encoded by $\mathcal{G}_0$ of bit size $s_0$, after every graph operation whose cleanup does not end the stretch, one can reconstruct $(\Phi, \lambda, \{P_x\}, \mathcal{W})$ (with each circuit of $\mathcal{W}$ preserved up to an individual cyclic shift) in a fresh shared binary SLP of bit size bounded by $P_r(s_0)$, where $P_r$ is a polynomial depending only on $r$ and completely independent of the number of preceding operations in the stretch.
\end{proposition}

\begin{proof}
Suppose the previous post-cleanup state had bit size at most $P_r(s_0)$ (initially $s_0$). Executing one graph operation and its cleanup (which involves at most $O_r(1)$ equal-rank tree deletions and chain suppressions and leaves every local turn graph $\Lk_G(v)$ connected) produces temporary circuits and temporary paths $P^{\mathrm{temp}}_x$ in Lemma~\ref{lem:letters} of bit size bounded by some fixed polynomial in $P_r(s_0) + s_0$. Rather than carrying that expanded grammar forward, we immediately rebuild both $\{P_x\}$ and $\mathcal{W}$ directly from $\mathcal{G}_0$ alone so that the resulting bit size is bounded by $P_r(s_0)$.

Specifically, at each actual turn $(a,b)$ occurring in $\Lk_G(v)$ ($|\Sigma_G| \le 2E$), compute an SLP for $R_{ab} = \red(\opp{P^{\mathrm{temp}}_a} P^{\mathrm{temp}}_b)$ by Proposition~\ref{prop:slp-toolkit}(4). By Lemma~\ref{lem:letters}(2), $R_{ab}$ has length at most $|W_{0,\ell}| - 1$ and occurs literally as a contiguous substring of $W_{0,\ell} W_{0,\ell}$ (or $\opp{W_{0,\ell}}\,\opp{W_{0,\ell}}$) for some $1 \le \ell \le t_0$. Using fully compressed pattern matching (Proposition~\ref{prop:slp-toolkit}(3)), locate an occurrence $(i_{ab}, j_{ab})$ of $R_{ab}$ inside the doubled frozen grammar $\mathcal{G}_0^{(2)}$ (or store $\varepsilon$ when $R_{ab} = \varepsilon$). Any matched occurrence spells the exact same literal string $R_{ab} \in \Sigma_{G_0}^*$, and its binary endpoints $i_{ab}, j_{ab}$ have $O(s_0)$ bits. Retain the identity of the chosen frozen root and orientation along with each offset pair. The temporary paths can now be discarded after the following change of vertex images.

Now at each vertex $v \in V(G)$, pick a reference direction $d_v \in \mathrm{Out}_G(v)$ and slide the vertex image $\Phi(v)$ along $P^{\mathrm{temp}}_{d_v}$ to $\widetilde{\Phi}(v) = o_{G_0}(\lambda(d_v))$, replacing $P^{\mathrm{temp}}_a$ for every $a \in \mathrm{Out}_G(v)$ by $\widetilde{P}_a = \red(\opp{P^{\mathrm{temp}}_{d_v}} P^{\mathrm{temp}}_a)$ and $\Phi(x)$ by $\widetilde{\Phi}(x) = \red(\widetilde{P}_x \lambda(x) \opp{\widetilde{P}_{\opp{x}}}) = \red(\opp{P^{\mathrm{temp}}_{d_{o(x)}}} \Phi(x) P^{\mathrm{temp}}_{d_{t(x)}})$. This vertex homotopy preserves the free homotopy class of every closed circuit, preserves~\eqref{eq:mark} and~\eqref{eq:interval}, and allows $\widetilde{P}_a$ to be constructed \emph{solely from $\mathcal{G}_0^{(2)}$}: because $\Lk_G(v)$ is connected on at most $2E$ vertices, choose a simple path $d_v = a_0, a_1, \dots, a_m = a$ ($m < 2E$) in $\Lk_G(v)$ and freely reduce the concatenation $R_{a_0 a_1} R_{a_1 a_2} \cdots R_{a_{m-1} a_m}$ of at most $2E - 1$ composition-system slices of $\mathcal{G}_0^{(2)}$, which telescopes in the path groupoid of $G_0$ to $\red(\opp{\widetilde{P}_{d_v}} \widetilde{P}_a) = \widetilde{P}_a$. Converting these $O_r(1)$ slices of $\mathcal{G}_0^{(2)}$ to a binary SLP and freely reducing by Proposition~\ref{prop:slp-toolkit}(2),(4) produces $\{\widetilde{P}_x\}$ and $\{\widetilde{\Phi}(x)\}$ of bit size $s_1 \le C_1(r) s_0^{c_1}$ for constants $C_1(r), c_1$ depending only on $r$ and the fixed exponents of Proposition~\ref{prop:slp-toolkit}.

Next choose a basepoint $v_* \in V(G)$, set $v_0 = \widetilde{\Phi}(v_*) \in V(G_0)$, and fix maximal spanning trees $\mathcal{T} \subset G$ and $\mathcal{T}_0 \subset G_0$. Let $\gamma_1,\dots,\gamma_q$ and $\delta_1,\dots,\delta_q$ be the fundamental loops of the non-tree edges $e_1,\dots,e_q \in E(G) \setminus E(\mathcal{T})$ (based at $v_*$) and $f_1,\dots,f_q \in E(G_0) \setminus E(\mathcal{T}_0)$ (based at $v_0$). Erasing $E(\mathcal{T}_0)$-edges from $\widetilde{\Phi}(\gamma_1),\dots,\widetilde{\Phi}(\gamma_q)$ and freely reducing in $F(f_1,\dots,f_q)$ yields a shared binary SLP of bit size $\mathrm{poly}_r(s_0)$ for the free basis $(g_1,\dots,g_q)$ of $\pi_1(G_0, v_0) \cong F(f_1,\dots,f_q)$ representing $\widetilde{\Phi}_*(\gamma_1),\dots,\widetilde{\Phi}_*(\gamma_q)$. By hypothesis, invert $(g_1,\dots,g_q)$ in deterministic time $\mathrm{poly}_r(s_0)$ to obtain SLPs $\psi_1,\dots,\psi_q$ in $q$ formal generators satisfying $\psi_j(g_1,\dots,g_q) =_{F_q} f_j$. Finally, take the \emph{frozen} circuits $\mathcal{W}_0$ in $\mathcal{G}_0$, erase all $E(\mathcal{T}_0)$-edges (which gives the exact expression of a $v_0$-based $\mathcal{T}_0$-conjugate of each $W_{0,\ell}$ in $(\delta_1,\dots,\delta_q)$), substitute $f_j \mapsto \psi_j(\gamma_1,\dots,\gamma_q)$ using the shared inverse SLPs, with each generator replaced at the bottom by its $O_r(1)$-length loop over $\Sigma_G$, and apply compressed cyclic reduction in the free group on $E(G)$ by Proposition~\ref{prop:slp-toolkit}(4). Because $\widetilde{\Phi}$ is a homotopy equivalence and immersed representatives of nontrivial free homotopy classes of circuits in a graph $G$ are unique up to cyclic shift, the resulting cyclically reduced words recover $\mathcal{W}$ up to individual cyclic shifts, with total bit size bounded by a fixed polynomial $P_r(s_0)$ in $s_0$ alone. Consequently every intermediate step in the entire stretch operates on inputs of bit size at most $P_r(s_0) + s_0$ and runs in deterministic time $\mathrm{poly}_r(s_0)$.
\end{proof}

\section{Deterministic compressed trace reading and Stallings folding with generator words}\label{sec:fold}

We now supply the deterministic polynomial-time compressed subgroup witness and basis-inversion algorithm required by Proposition~\ref{prop:reset} and Theorem~\ref{thm:many}(3), keeping this section completely independent of Sections~\ref{sec:graphs}--\ref{sec:reset}.

\subsection*{Compressed deterministic trace reading}
Consider a finite directed multigraph with an explicitly listed vertex (state) set $V$ (including any isolated vertices), a start state $s_{\mathrm{init}} \in V$, and an indexed list of directed transitions $e_0,\dots,e_{m-1}$, where $e_\ell = (u_\ell, v_\ell, L_\ell)$ goes from $u_\ell \in V$ to $v_\ell \in V$ and carries a \emph{nonempty} word $L_\ell \in \Sigma^+$ over a finite alphabet $\Sigma$. Assume \emph{first-letter determinism}: for every state $u \in V$, the transitions leaving $u$ have pairwise distinct first letters. A \emph{trace} of a directed transition walk $e_{\ell_1}, \dots, e_{\ell_q}$ ($q \ge 0$) is its word of transition indices $(\ell_1,\dots,\ell_q) \in \{0,\dots,m-1\}^*$.

\begin{lemma}[Longest explicit-state prefix with compressed trace]\label{lem:traces}
Given an explicit state set $V$, a start state $s_{\mathrm{init}} \in V$, and a shared binary SLP $\mathcal{G}$ (write $s$ for the total bit size, including the explicit graph and alphabet, with $|V| + m + |\Sigma| \le s$) encoding a test word $W \in \Sigma^*$ and nonempty first-letter-deterministic transition labels $L_0,\dots,L_{m-1} \in \Sigma^+$, one can compute in deterministic bit time polynomial in $s$ the maximum binary length $N_{\max} \in [0,|W|]$ of a prefix of $W$ spelled by a transition walk starting at $s_{\mathrm{init}}$ and ending at a state in $V$, together with that terminal state $v_{\mathrm{end}} \in V$ and a binary SLP over $\{0,\dots,m-1\}$ expanding to its unique trace.
\end{lemma}

\begin{proof}
First delete empty expansions in nonempty words, bypass aliases, and use densely numbered states and symbols. Maintain a single shared grammar (allowing arbitrary finite right-hand sides of terminals and strictly earlier variables) with separate unreferenced top expressions for the current test string $W$ and for each \emph{long} transition ($|L_\ell| \ge 2$), while storing $1$-letter transitions explicitly as triples $(u_\ell, v_\ell, a_\ell)$. If $|W| = 0$, return $(0, s_{\mathrm{init}}, \varepsilon)$; if $|W| = 1$ (say $W = a$), return $(1, v_\ell, (\ell))$ if an explicit $1$-letter transition $e_\ell = (s_{\mathrm{init}}, v_\ell, a)$ exists, and $(0, s_{\mathrm{init}}, \varepsilon)$ otherwise (a long transition starting with $a$ cannot finish at an explicit state after one letter).

When $|W| \ge 2$, we alternate two recompression half-rounds---a \emph{block} half-round followed by a \emph{pair} half-round, adapting Je{\.z}~\cite[Theorem~1 of the preprint]{Jez2012} to track partial prefixes and transition traces---until $|W| \le 1$. In each half-round, let $V_{\mathrm{old}}$ and $e_0,\dots,e_{m_{\mathrm{old}}-1}$ be the incoming states and transitions. Whenever an old long transition $e_\ell$ is split into $2$ or $3$ pieces below, we allocate \emph{fresh private intermediate states} strictly outside $V_{\mathrm{old}}$ (explicitly reserving all of $V_{\mathrm{old}}$, including isolated states such as an isolated $s_{\mathrm{init}}$), attach the empty output word $\varepsilon$ to every piece before the last, and attach the $1$-letter output $(\ell)$ solely to the \emph{last} piece. Every shortcut concatenated from explicit pieces receives the concatenation of their outputs. Thus any walk in the split graph ending at a private state omits its incomplete final old transition from its output trace.

\emph{Block half-round.} Replace every maximal run $a^j$ ($j \ge 1$) in $W$ by a fresh block symbol $[a,j]$. Decompose each old transition conceptually $e_\ell = (u,v,L)$ into maximal runs $L = a_1^{j_1} \cdots a_k^{j_k}$ ($a_i \ne a_{i+1}$):
\begin{itemize}
\item if $k = 1$ ($|L| = j_1 \ge 1$, a sole run, exposed once), record one explicit unary piece $u \xrightarrow{a_1^{j_1}, (\ell)} v$;
\item if $k = 2$, allocate private $p_1$ and record two explicit unary pieces $u \xrightarrow{a_1^{j_1}, \varepsilon} p_1$ and $p_1 \xrightarrow{a_2^{j_2}, (\ell)} v$;
\item if $k \ge 3$, allocate private $p_1, p_2$, record explicit unary pieces $u \xrightarrow{a_1^{j_1}, \varepsilon} p_1$ and $p_2 \xrightarrow{a_k^{j_k}, (\ell)} v$, and emit one interior transition $p_1 \xrightarrow{[a_2,j_2]\cdots [a_{k-1},j_{k-1}], \varepsilon} p_2$.
\end{itemize}
Let $\mathcal{R}_{\mathrm{blk}}$ be the set of block symbols $[a,j]$ occurring in the compressed test or in any interior transition. For each fixed letter $a$, old first-letter determinism and the single outgoing piece at each private state imply that the explicit unary $a$-pieces form a partial function (out-degree at most~$1$ at every state of $V_{\mathrm{new}}$) with positive binary integer lengths. Starting from any state $q \in V_{\mathrm{new}}$ and budget $B \ge 1$, following this partial function visits at most $|V_{\mathrm{new}}| + 1$ states before stopping or repeating a state; integer division with remainder of the remaining budget by the positive cycle weight counts full extra laps (whose trace output is built by binary repeated squaring), followed by at most $|V_{\mathrm{new}}|$ post-cycle steps, yielding both the exact-sum test (zero unused budget after the final steps) and the longest explicit unary walk of weight $\le B$. For every $q \in V_{\mathrm{new}}$ and every $[a,j] \in \mathcal{R}_{\mathrm{blk}}$ whose exact-$j$ walk from $q$ succeeds (reaching $q'$ with trace SLP $\tau$), emit the $1$-letter shortcut $q \xrightarrow{([a,j]), \tau} q'$, and discard all explicit unary pieces from the new graph (retaining them as temporary data for the backward pass). Because no explicit unary piece leaves an interior-origin state $p_1$ ($k \ge 3$) and at most one shortcut per $[a,j] \in \mathcal{R}_{\mathrm{blk}}$ leaves any other state, the new graph is first-letter deterministic over $\mathcal{R}_{\mathrm{blk}}$.

\emph{Pair half-round.} After a block half-round, if $|W| \ge 2$, no two adjacent symbols of $W$ are equal. Count adjacent pairs in $W$ with multiplicity by the rule-boundary method. Choose a partition $\Sigma_L\sqcup\Sigma_R$ of the whole current alphabet. Independently assigning letters to equiprobable sides puts each adjacency in $\Sigma_L\times\Sigma_R$ with probability $1/4$. Assign letters in fixed order, maximizing the conditional expectation at each step. Use weight one for a confirmed cross pair, zero for an impossible pair, one half when just one endpoint is fixed compatibly, and one quarter when neither is fixed, in each case times multiplicity. Since the two choices average to the preceding expectation, the final cross weight is at least $(|W|-1)/4$. Replace each occurrence of $(x,y) \in \Sigma_L \times \Sigma_R$ (which are pairwise disjoint along any string) by a fresh pair symbol $\langle x,y\rangle$. Treat old one-letter transitions as explicit unit pieces with their own index as output. For each old long transition expose its first symbol as a unit piece if it belongs to $\Sigma_R$, and its last symbol if it belongs to $\Sigma_L$. Keep any nonempty remaining interior as one transition, compressing its selected pairs. Wire the resulting pieces in order using exactly one private state at each join, including just one for a length-two label of type $RL$. Put the old index on the last piece only. \emph{Retain all explicit unit pieces as transitions in the new graph}, including the exposed ones, since they can be read singly. For every state $q$ and every requested pair symbol $\langle x,y\rangle$ occurring in the new test or interiors, if explicit unit pieces $q \xrightarrow{x, \tau_1} q_1$ and $q_1 \xrightarrow{y, \tau_2} q_2$ exist, emit the $1$-letter shortcut $q \xrightarrow{(\langle x,y\rangle), \tau_1\tau_2} q_2$. First-letter determinism persists: fresh pair symbols $\langle x,y\rangle$ cannot collide with retained singletons; two unexposed interiors at $q \in V_{\mathrm{old}}$ come from distinct old transitions whose distinct first letters in $\Sigma_L$ keep their new first letters ($l$ or $\langle l,r\rangle$) distinct; and a shortcut $\langle l,r\rangle$ at $q \in V_{\mathrm{old}}$ requires an old $1$-letter transition starting with $l$, excluding any long transition at $q$ starting with $l$. At a private origin there is just one outgoing piece before shortcuts, and an interior competes with none. Furthermore, $|W|$ drops from $m' \ge 2$ to at most $m' - \lceil(m'-1)/4\rceil \le (3m'+1)/4$, so $O(\log_2(1+|W_0|)) = O(s+1)$ half-rounds reduce $|W|$ to $\le 1$.

\emph{Grammar boundary popping and polynomial bit size.} Process variables from children to parents. At each reference to a child, insert its popped boundary records on the appropriate sides of its surviving interior, dropping the reference if that interior is empty. In a block step merge adjacent explicit powers of the same symbol, pop the outer maximal runs (a sole run only once), then encode the remaining explicit powers by block symbols. In a pair step pop an initial right-side letter and a final left-side letter when present, then contract adjacent explicit selected pairs. Use the same procedure on long transition tops, with the popped parts becoming the graph pieces, and leave the test top unpopped. Use consistent fresh symbols throughout a half-round.

To see why this suffices, consider a retained child before compression. Its outer runs in a block step are separated from the exterior by the popped runs of distinct neighboring letters. In a pair step a retained interior can still start in $\Sigma_R$. In that case it has a popped $\Sigma_R$ immediately before it, so a selected pair cannot cross there. If no initial symbol was popped, the initial letter belongs to $\Sigma_L$ and no selected pair can enter it. The final-letter argument is symmetric. Any guard passed on at a parent's boundary remains on that side for the parent's callers. Thus the boundary records needed at the parent are explicit, and all cross-boundary compressions can be done on the explicit records. In particular the set of requested symbols can be read from rules reachable from the new tops, regardless of the expanded lengths.

Crucially, each child variable reference is replaced by \emph{at most one} variable reference plus at most two terminal records, so the total count $R_j$ of variable references across all rules and tops satisfies $R_{j+1} \le R_j \le R_0 = O(s)$, and the total right-hand-side token length satisfies $S_j \le S_0 + 2 j R_0 = O((j+1)s) = O(s^2)$ across all $j = O(s+1)$ half-rounds, with every binary run length bounded by $s + 1$ bits. Likewise, shortcuts always have length~$1$, so the number of long transitions never exceeds $m \le s$; each half-round adds at most $2m$ private states, giving $|V_j| \le |V_0| + 2jm = O(s^2)$. Because every block half-round replaces the entire active alphabet by $\mathcal{R}_{\mathrm{blk}}$ of size $|\mathcal{R}_{\mathrm{blk}}| \le S_{j+1} = O(s^2)$ (and the ensuing pair half-round adds at most $O(s^2)$ pair symbols), the active alphabet at every level has size $O(s^2)$, and first-letter determinism bounds the transition count at every level by $|E_j| = O(|V_j| \cdot s^2) = O(s^4)$.

\emph{Backward prefix and trace recovery.} Inductively from the bottom back to the original graph, suppose we have the longest prefix of $W_{\mathrm{new}}$ ending at \emph{any} state $j_{\mathrm{new}} \in V_{\mathrm{new}}$ (length $n_{\mathrm{new}}$, endpoint $j_{\mathrm{new}}$, trace SLP $u_{\mathrm{new}}$ over $E_{\mathrm{new}}$). Map each token of $E_{\mathrm{new}}$ to a shared rule for its $E_{\mathrm{old}}$-output word, copy each rule of $u_{\mathrm{new}}$ once over those shared token definitions to obtain $u$, and if $n_{\mathrm{new}} < |W_{\mathrm{new}}|$, inspect the next symbol $t = W_{\mathrm{new}}[n_{\mathrm{new}}+1]$ (indexed by Proposition~\ref{prop:slp-toolkit}(1)) and try the longest proper-token extension from $j_{\mathrm{new}}$ using only the temporary explicit pieces of this half-round: for $t = [a,k]$ in a block step, run the unary partial-function walk from $j_{\mathrm{new}}$ on $a$ with budget $k - 1$; for $t = \langle x,y\rangle$ in a pair step, traverse the single unit piece $(j_{\mathrm{new}}, x)$ if present (an uncontracted singleton has no nonempty proper prefix). Append the extension's $E_{\mathrm{old}}$-output to $u$. Any trailing piece ending at a private state of $V_{\mathrm{new}} \setminus V_{\mathrm{old}}$ contributed output $\varepsilon$, so $u$ automatically consists of the complete $E_{\mathrm{old}}$-transitions traversed up to the last $V_{\mathrm{old}}$-state reached; summing old transition lengths along $u$ gives $N_{\max}$ in $G_{\mathrm{old}}$, and its terminal state is $v_\ell \in V_{\mathrm{old}}$ where $\ell$ is the last token of $u$ (or $s_{\mathrm{init}}$ if $u = \varepsilon$).

To prove maximality, expand the new walk and any extension into the split graph. This is an actual prefix walk, and omitting its incomplete final transition recovers a valid old walk. Conversely, consider any old walk spelling a prefix and ending at an old vertex. It traverses its old transitions completely. In a block step, every retained interior has different neighboring run letters on both sides. In a pair step, the boundary argument just given applies to complete labels too. In particular an unexposed final letter is in $\Sigma_R$ and cannot start a selected pair with the unread test suffix. Therefore no new token straddles a retained interior boundary of the walk. If the walk ends at a token boundary, the entire walk compresses to a path. Otherwise its initial $r$ full tokens compress to a path ending at a new or old state, and the remaining proper prefix of the next token traverses only explicit whole pieces. This includes a stop after the first letter of a pair and stops between pieces of a unary run. In either case $r\le n_{\mathrm{new}}$. If strictly smaller, determinism in the split graph puts the old stop along the expansion of the computed path. At equality the endpoint after the full tokens must be $j_{\mathrm{new}}$, and the greedy extension reaches at least as far. Dropping an incomplete final transition cannot discard any earlier completed old transition.

A unary shortcut can cost $O(|V_{\mathrm{new}}|+s+1)$ binary output rules for the initial segment, cycle, binary powers and final fragment, even when the new input label is one letter. With $O(s^4)$ transitions, allow $O((s+1)^6)$ rules per backward layer including the extra extension. When substituting, put new definitions below the existing trace grammar, redirect its terminal references and retain only one copy of its rules. Consequently $O((s+1)^7)$ rules suffice in total. Binary indices have logarithmic size in the rule count, and weighted lengths can be summed by dependency order with polynomially many bits. This gives a polynomial bit-size trace and deterministic polynomial bit time.
\end{proof}

\begin{corollary}[Stopping inside an edge interior]\label{cor:interior-prefix}
Under the hypotheses of Lemma~\ref{lem:traces} (including on an undirected graph whose edges carry nonempty reduced words in $\Sigma_r^+$ with $\ell(\opp{e}) = \opp{\ell(e)}$ and distinct outgoing first letters at every vertex, viewing the two orientations of each edge as transitions), with readability meaning whole directed transitions followed by at most one partial transition, one can find in deterministic polynomial bit time the longest prefix of $W$ readable along the graph even if it stops in the interior of a transition, subdividing at most one edge at the stopping offset.
\end{corollary}

\begin{proof}
Run Lemma~\ref{lem:traces} to consume the maximal prefix $W[1..N_{\max}]$ ending at an explicit vertex $v_{\mathrm{end}}$. If $N_{\max} < |W|$, at most one transition $e$ leaving $v_{\mathrm{end}}$ shares the first letter $W[N_{\max}+1]$; compute $j = \LCP(\ell(e), W[N_{\max}+1..|W|])$ by Proposition~\ref{prop:slp-toolkit}(3). Maximality of $N_{\max}$ forces $0 < j < |\ell(e)|$ whenever such $e$ exists, so subdividing $e$ (and $\opp{e}$) at offset $j$ reaches the exact stopping vertex. If there is no such transition, stop at $v_{\mathrm{end}}$. In the undirected application the test word is reduced, which rules out turning back at an interior point of the subdivision. The unrestricted directed formulation never allows such a turn.
\end{proof}

\subsection*{Compressed Stallings folding with formal generator expressions}

\begin{proposition}[Subgroup membership witnesses and fixed-rank basis inversion]\label{prop:witness}
Fix $k \ge 0$ and a finite free-group alphabet $\Sigma_r$. Given a shared binary SLP $\mathcal{G}$ of bit size $s$ representing $g_1,\dots,g_k \in F_r$ and $w \in F_r$, one can decide in deterministic bit time polynomial in $s$ whether $w \in \langle g_1,\dots,g_k\rangle$, and on positive instances output a binary SLP of polynomial bit size over the formal alphabet $\Sigma_k = \{t_1, t_1^{-1},\dots,t_k, t_k^{-1}\}$ evaluating to $w$ under $\ev(t_i) = g_i$. In particular, for fixed $r \ge 0$, any shared binary SLP encoding an ordered free basis $(g_1,\dots,g_r)$ of $F_r$ has a deterministic polynomial-time computable shared binary SLP inverse $(h_1,\dots,h_r)$ satisfying $h_j(g_1,\dots,g_r) = x_j$ and $g_i(h_1,\dots,h_r) = x_i$ in $F_r$ for all $1 \le i,j \le r$.
\end{proposition}

\begin{proof}
Decision and folded subgroup-graph construction are due to Linton~\cite[Theorems~5.7--5.8 and Corollary~5.9]{Linton2023}; we enrich recursive longest-edge folding with a global output-word invariant valid even when $g_1,\dots,g_k$ are trivial or dependent. Freely reduce the input labels by Proposition~\ref{prop:slp-toolkit}(4) and form the initial global graph $G$ with one vertex $*$ and, for each $i \in \{1,\dots,k\}$ with $\red(g_i) \ne \varepsilon$, one loop $e_i \colon * \to *$ carrying input label $\ell(e_i) = \red(g_i) \in \Sigma_r^+$ and output word $D_{e_i} = t_i \in \Sigma_k^*$ (with $\ell(\opp{e}) = \opp{\ell(e)}$ and $D_{\opp{e}} = \opp{D_e}$ on every edge throughout). Call a subgraph $A \subseteq E(G)$ \emph{immersed} if at every vertex all incident directions of $A$ have distinct first letters in $\Sigma_r$.

We maintain a mathematical witness assignment $v \mapsto h_v \in F_r$ on $V(G)$ (used solely in the correctness proof and never computed) such that every oriented edge $e \colon u \to v$ in the \emph{entire} global graph $G$---including edges set aside by outer recursive calls or temporarily parked---satisfies in $F_r$:
\begin{equation}\label{eq:lift}
\ev(D_e) = h_u \, \ell(e) \, h_v^{-1}, \qquad h_* = 1.
\end{equation}
Initially $V(G) = \{*\}$, $h_* = 1$, and $\ev(t_i) = g_i = 1 \cdot \ell(e_i) \cdot 1^{-1}$. Write $D_U$ and $\ell(U)$ for concatenations along any edge walk $U$. Five elementary edits preserve~\eqref{eq:lift} globally and preserve the subgroup $\langle g_1,\dots,g_k\rangle \le F_r$ of labels of closed walks based at $*$:
\begin{enumerate}
\item \emph{Subdivision:} splitting $\ell(e) = X Y$ ($X,Y \in \Sigma_r^+$) on $e \colon u \to v$ at a fresh vertex $z$ sets $h_z = h_u X$, $e_1 \colon u \to z$ with $(\ell(e_1), D_{e_1}) = (X, \varepsilon)$, and $e_2 \colon z \to v$ with $(\ell(e_2), D_{e_2}) = (Y, D_e)$.
\item \emph{Unmarked suppression and leaf pruning:} if a vertex $z \ne *$ has no incident edges outside the active set $A$: when $\deg_A(z) = 1$, delete $z$ and its pendant edge (backtracking at a leaf cancels in $F_r$); when $\deg_A(z) = 2$ on distinct edges $e_1 \colon u \to z$ and $e_2 \colon z \to v$, replace them by $e' \colon u \to v$ with $\ell(e') = \red(\ell(e_1)\ell(e_2))$ and $D_{e'} = D_{e_1} D_{e_2}$ (applying rule~(3) immediately if $\ell(e') = \varepsilon$).
\item \emph{Trivial-label contraction and null-loop deletion:} if $e \colon u \to v$ acquires $\ell(e) = \varepsilon$, then $\ev(D_e) = h_u h_v^{-1}$. If $u = v$ (a null loop arising from a relation among $g_1,\dots,g_k$), simply delete $e$ (traversing $\ell(e) = 1$ contributes nothing to group labels at $*$). If $u \ne v$, reverse $e$ if $v = *$ so that $v \ne *$ ($*$ and $h_* = 1$ are preserved), delete $e$, identify $v$ into $u$ (retaining $h_u$), and for \emph{every other edge $f$ in the global graph $G$} (including set-aside and parked edges), prepend $D_e$ to $D_f$ if $o(f) = v$ and append $D_e^{-1}$ to $D_f$ if $t(f) = v$ (doing both, $D_f \mapsto D_e D_f D_e^{-1}$, on loops at $v$), so $(h_u h_v^{-1})(h_v \ell(f) h_w^{-1}) = h_u \ell(f) h_w^{-1}$ restores~\eqref{eq:lift} everywhere.
\item \emph{Endpoint slide:} if $e \colon u \to v$ has literal factorization $\ell(e) = \ell(U) Z \opp{\ell(V)}$ along walks $U \colon u \to u'$ and $V \colon v \to v'$ avoiding $e,\opp{e}$, replace $e$ by $e' \colon u' \to v'$ with $\ell(e') = Z$ and $D_{e'} = D_U^{-1} D_e D_V$ (telescoping~\eqref{eq:lift} gives $\ev(D_{e'}) = h_{u'} Z h_{v'}^{-1}$), applying rule~(3) if $Z = \varepsilon$.
\item \emph{Loop stem insertion:} if a loop $e \colon u \to u$ has nonempty reduced label $Z = L Y \opp{L}$ with $L \ne \varepsilon$ and $Y \ne \varepsilon$ cyclically reduced, replace $e$ by a stem $s \colon u \to z$ with $(\ell(s), D_s) = (L, \varepsilon)$ and a loop $e' \colon z \to z$ with $(\ell(e'), D_{e'}) = (Y, D_e)$ at a fresh vertex $z$ with $h_z = h_u L$.
\end{enumerate}

Define the recursive procedure $\mathsf{Fold}(A)$ on a connected active subgraph with edge set $A\subseteq E(G)$, retaining its last vertex when all active edges disappear: let $M_{\mathrm{in}}$ be the set of \emph{incoming marked vertices} of the call, defined as $(\{*\} \cup \{\text{endpoints of edges outside }A\}) \cap V(A)$ at call entry, and maintain a stack $P_{\mathrm{park}}$ of edges parked during this call. Repeat the following core loop:
\begin{itemize}
\item First exhaust rule~(2) on $A$, protecting the current marks $M_{\mathrm{cur}}$, namely all active vertices that are $*$ or incident to an outside edge (keeping $1$ vertex on a pure self-loop circle). Next, while $A$ contains any vertex of $\deg_A = 1$ (necessarily in $M_{\mathrm{cur}}$), remove one such leaf and push its edge onto $P_{\mathrm{park}}$, recording the removed leaf as child. Protect the remaining endpoint by the new outside edge. If the last edge is removed, keep the remaining endpoint as root.
\item If the remaining core $A$ is immersed (including $A = \varnothing$), exit the core loop.
\item Otherwise select an edge $e \in A$ of \emph{maximum} label length $|X| = |\ell(e)|$, remove $e$ from $A$ (keeping $e \in E(G)$ so contractions inside child calls still update $D_e$), partition the remaining active graph into its connected components ($1$ component if $e$ was not a bridge of the leafless core, or $2$ components if $e$ was a bridge, in which case each side of the leafless core contains a cycle and thus strictly smaller rank than the core), recursively invoke $\mathsf{Fold}(C)$ on each component $C$, and reunite the immersed results into $A$.
\item Reattach $e \colon u \to v$ to the immersed graph $A$: using Corollary~\ref{cor:interior-prefix}, read from $u$ the longest prefix of $X$ in $A$ (walk $U \colon u \to u'$, subdividing at most once, and save the SLP $D_U$ \emph{before} the second read; any subdivision of an edge $f$ during the second read splits $D_f = \varepsilon \cdot D_f$ and therefore leaves $\ell(U)$, $u'$, and $D_U$ valid without modification), then read from $v$ the longest prefix of $\opp{X[|\ell(U)|+1..|X|]}$ in $A$ (walk $V \colon v \to v'$), so $X = \ell(U) Z \opp{\ell(V)}$, and apply rule~(4). If $Z = \varepsilon$, rule~(3) contracts or deletes $e'$ and the core loop continues to its next iteration; if $Z \ne \varepsilon$, maximality of both reads prevents any first-letter conflict at $u'$ or $v'$, so adding $e'$ (when $u' \ne v'$) or applying rule~(5) to $Z = L Y \opp{L}$ (when $u' = v'$, simply add the loop if $L$ is empty, and otherwise use the stem, where $Z$ reduced and $Y$ cyclically reduced prevent conflicts at the stem tip as well) makes $A$ immersed and exits the core loop.
\end{itemize}
After the core loop exits, pop the parked edges from $P_{\mathrm{park}}$ in reverse (parent-before-child) order: for each edge $f \colon p \to c$ from its active parent $p$ to child $c$, read the longest prefix of $\ell(f)$ from $p$ in $A$ by Corollary~\ref{cor:interior-prefix}, slide $p$ along that walk by rule~(4), and either add the nonempty suffix edge to $A$ (still immersed by maximality) or identify $c$ into the reached vertex by rule~(3) (updating all incident edges, including unattached descendants still on $P_{\mathrm{park}}$). At its removal a parked child was a leaf. It remains outside the active graph, since operations inside the core identify only active vertices. Earlier parked descendants have yet to be restored. The roots of parked branches track all vertex identifications in the active graph. If a contracted child is $*$, keep its name as in rule~(3) and redirect the active vertex to it. In a bridge recursion the two active subgraphs are disjoint even after folding, since neither child can identify vertices outside itself.

\emph{Polynomial bound at fixed $k$.} At recursion depth $d \ge 0$, the active rank is at most $k - d$, so recursion depth is at most $k$. Here is the mark count in detail. At entry give one token to each marked vertex. During a core loop each protected active vertex has a token. An original outside incidence or $*$ stays marked, identifications combine token sets, and parking a leaf transfers its tokens to its parent. Thus a new protected vertex created by parking requires no new token. Subdivision and stems introduce no new outside incidences. During a recursive call give its own token to each distinct protected vertex it inherits, adding at most two tokens for the endpoints of the set-aside edge. On return, only images of pre-existing protected vertices can be protected by edges outside the parent after reattachment. This proves $|M_{\mathrm{in}}|\le 1+2d\le 2k+1$, starting from the one basepoint token. After suppression each degree-two vertex is protected, apart from the harmless one-vertex circle. A vertex newly reduced to degree two by parking is also protected. By the degree sum, the leafless core $A$ at selection has at most $\max(3k - 3 + (2k+1), (2k+1)+1) \le 5k + 1$ edges. Total label length $L_{\mathrm{tot}} = \sum_{f \in E(G)} |\ell(f)| \le k \cdot 2^s =: L_0$ never increases under any edit. In every continuing iteration ($Z = \varepsilon$), the longest core edge $e$ of length $|X| \ge M / (5k+1)$ disappears completely from the active core length $M = \sum_{f \in A} |\ell(f)|$, so the next selection's active core length $M'$ satisfies
\begin{equation}\label{eq:core-shrink}
M' \le M - |X| \le \Bigl(1 - \frac{1}{5k+1}\Bigr) M.
\end{equation}
Thus each call executes $O_k(1 + \log_2(1 + L_0)) = O_k(s+1)$ iterations and spawns at most $2$ child calls of strictly smaller rank per iteration, bounding the total number of calls and iterations across the entire depth-$\le k$ recursion tree by $O_k((s+1)^k)$. Immediately before parking in any iteration there are at most $2k+1$ protected vertices. Every leaf and every degree-two vertex is protected, except possibly on a pure circle. By the degree sum the number of vertices of degree at least three is at most $2k$ plus the number of leaves. Hence the active graph at this moment has $O_k(1)$ edges, bounding the number newly parked as well. Each parked edge is restored once. A rank-zero call has no nonempty leafless core, so the call bound also holds at depth $k$. Globally, new edges arise only from subdivisions ($\le 2$ per attach) and stems ($\le 1$ per call), so $|E(G)| = O_k((s+1)^k)$ at all times, and every global contraction reroute touches $O_k((s+1)^k)$ edges.

Store all input labels $\ell(f)$ in one persistent composition system $\mathcal{C}_{\mathrm{in}}$ (with parallel inverse rules): each subdivision, free-reduction concatenation via one $\LCP$ cut, middle slice $Z$, and cyclic cut $Z = L Y \opp{L}$ appends $O(1)$ rules to $\mathcal{C}_{\mathrm{in}}$, converting $\mathcal{C}_{\mathrm{in}}$ temporarily to a binary SLP only for $\LCP$ and Lemma~\ref{lem:traces} queries and discarding the temporary conversion afterwards; hence $\|\mathcal{C}_{\mathrm{in}}\| = \mathrm{poly}_k(s)$ additively. Separately, store all output words $D_f$ in one shared binary SLP $\mathcal{G}_{\mathrm{out}}$ over $\Sigma_k$ (never fed back into $\mathcal{C}_{\mathrm{in}}$): each trace SLP returned by Lemma~\ref{lem:traces} substitutes pointers to the existing $D_f$ rules once (adding $\mathrm{poly}_k(s)$ rules without copying $\mathcal{G}_{\mathrm{out}}$), and each suppression, slide, or contraction reroute adds $O(1)$ binary concatenations per affected edge, keeping $\|\mathcal{G}_{\mathrm{out}}\| = \mathrm{poly}_k(s)$. Memoize inverse output rules as soon as each rule is made, so no inversion copies a previous grammar. Store a new persistent edge label as a slice of the previous label using the two binary read lengths. Even for an exponentially long walk, the input-label system never stores a concatenation over its expanded trace. All deletions and suppressions can be charged to original or newly created edges, since suppression decreases the edge count. No repeated conversion is fed back to the persistent system.

\emph{Final membership and witness readout.} After the top-level $\mathsf{Fold}$ finishes, the entire global graph $G_{\mathrm{end}}$ is immersed with basepoint $*$ ($h_* = 1$). Compute $w_0 = \red(w)$ and run Lemma~\ref{lem:traces} from $*$ on $w_0$ in $G_{\mathrm{end}}$. If $w \in \langle g_1,\dots,g_k\rangle$, let $Q = f_1 \cdots f_q$ be a shortest closed walk at $*$ with $\red(\ell(Q)) = w_0$; minimality forbids backtracking $f_{j+1} = \opp{f_j}$, and immersion of $G_{\mathrm{end}}$ then forbids any boundary cancellation between $\ell(f_j)$ and $\ell(f_{j+1})$, so $\ell(Q) = w_0$ literally. Thus $w \in \langle g_1,\dots,g_k\rangle$ if and only if Lemma~\ref{lem:traces} returns $N_{\max} = |w_0|$ and $v_{\mathrm{end}} = *$, in which case substituting $D_f$ along the returned trace $P$ gives an SLP $D_P$ over $\Sigma_k$ with $\ev(D_P) = h_* \ell(P) h_*^{-1} = w_0 =_{F_r} w$ by~\eqref{eq:lift}. For a free basis $(g_1,\dots,g_r)$ of $F_r$, reading $w = x_1,\dots,x_r$ outputs SLPs $(h_1,\dots,h_r)$ with $h_j(g_1,\dots,g_r) =_{F_r} x_j$; since $\varphi(x_i) = g_i$ is an automorphism of $F_r$, its right inverse $\psi(x_j) = h_j(x_1,\dots,x_r)$ equals $\varphi^{-1}$ and is automatically a two-sided inverse.
\end{proof}

\section{Proofs of the main theorems and simultaneous placements}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:main} and Theorem~\ref{thm:many}(1)]
Syntactic checks and boundary ranks $r \in \{0,1\}$ were established in Proposition~\ref{prop:kapovich-encoding} and Remark~\ref{rem:low-ranks}; assume $r \ge 2$. Proposition~\ref{prop:witness} supplies the fixed-rank SLP basis inversion required by Proposition~\ref{prop:reset}.

Given roots $o_1,\dots,o_t$ over $\Sigma_r$, compute $\red(W_{\mathcal{G}}(o_\ell)) = c_\ell w_{\ell,0} \opp{c_\ell}$ by Proposition~\ref{prop:slp-toolkit}(4) and discard trivial inputs ($w_{\ell,0} = \varepsilon$); if none remain, return $s = 0$ (and, in the one-word case, $q=0$ and a negative primitivity answer) and $(x_1,\dots,x_r)$ as complement. Otherwise apply initial cleanup (Lemma~\ref{lem:cleanup-factors}) to $(R_r, \{w_{\ell,0}\})$, obtaining cleaned connected child components together with explicit edge-loop words in $R_r$ expressing the fixed spanning-tree basis of each child component and the initial complement generators.

On each cleaned connected component $(G_0,\mathcal{W}_0)$ of rank $q \in [1,r]$ with fixed basepoint $v_0 \in V(G_0)$, fixed spanning tree $\mathcal{T}_0 \subset G_0$, and $\mathcal{T}_0$-fundamental basis $(\delta_1,\dots,\delta_q)$ of $\pi_1(G_0, v_0)$: Whenever an intermediate vertex maps to a different basepoint of $G_0$, use the unique $\mathcal T_0$-path from $v_0$ to its image to change basepoints on the entire group. This path disappears in tree coordinates.
\begin{itemize}
\item If $q = 1$, $G_0$ is already a terminal $1$-edge loop circle with basis $(\delta_1)$. Read each assigned circuit as its signed power of this loop for the required representative.
\item If $q \ge 2$, run the phase schedule of Proposition~\ref{prop:schedule-bound} for $O_r((1+\log_2 N)^{E+2})$ operations, invoking Proposition~\ref{prop:reset} after every cleanup that stays within the stretch so that every intermediate grammar and marking has bit size bounded by $\mathrm{poly}_r(s_0)$ in the frozen stretch input size $s_0$.
  \begin{itemize}
  \item If the stretch ends at a terminal component $G$ satisfying Lemma~\ref{lem:stop} (after a reset, with $\widetilde{\Phi} \colon G \to G_0$ and the indicated basepoint convention), output the $\mathcal{T}_0$-collapsed $\widetilde{\Phi}$-images of the $\mathcal{T}$-fundamental basis $(\gamma_1,\dots,\gamma_q)$ of $\pi_1(G, v_*)$ as a single factor block of rank $q$ in $F(\delta_1,\dots,\delta_q)$, and map each carried terminal circuit $W_\ell$ to $z^{(G_0)}_\ell \in \langle \widetilde{\Phi}_*(\gamma_1),\dots,\widetilde{\Phi}_*(\gamma_q)\rangle$ by erasing $E(\mathcal{T})$-edges from $W_\ell$ and substituting $\gamma_i \mapsto \widetilde{\Phi}_*(\gamma_i)$.
  \item If an operation triggers a strict rank drop or vertex separation on $G$, retain the pre-cleanup temporary marking $\Phi_{\mathrm{temp}} \colon G \to G_0$ (already of bit size $\mathrm{poly}_r(s_0)$ without another reset), apply Lemma~\ref{lem:cleanup-factors}(1) to express the spanning-tree bases of the new cleaned child components $G'_1,\dots,G'_{s'}$ (each conjugated as a whole group by its fixed tree path $\widehat{\tau}_j$) and the $b$ new complement loops as $\mathcal{T}_0$-collapsed words in $F(\delta_1,\dots,\delta_q)$ of bit size $\mathrm{poly}_r(s_0)$, retain the immersed circuits on the cleaned child graph, solve each child $(G'_j, \mathcal{W}'_j)$ recursively inside $\pi_1(G'_j, v'_j)$, and substitute the child's basis words and its circuit representatives in $F(\delta_1,\dots,\delta_q)$ at the bottom of the returned child SLPs. Because the recursive call operates purely inside $\pi_1(G'_j, v'_j)$, any basis and complement returned for $\pi_1(G'_j, v'_j)$ pushes forward along the injective free-factor embedding $\iota_j \colon \pi_1(G'_j, v'_j) \hookrightarrow \pi_1(G_0, v_0)$ to a valid basis of $\iota_j(\pi_1(G'_j, v'_j))$, preserving the outer complement and other child factors identically.
  \end{itemize}
\end{itemize}
By Lemma~\ref{lem:cleanup-factors}(2), the stretch-tree potential $\Psi \in \{0,\dots,r-1\}$ drops strictly at every branching node, so the stretch tree has depth at most $r$ and at most $2r - 1$ nodes; composing at most $r$ polynomials of $r$-dependent degree yields deterministic polynomial total bit time and polynomial output bit size in $\|\mathcal{G}\|$.

Let $B_1,\dots,B_s, B_{\mathrm{comp}}$ be the resulting partitioned ambient basis of $F_r$, generating $A_a = \langle B_a\rangle$ ($1 \le a \le s$). To verify refinement, let $\mathcal{A}' = \{[A'_1],\dots,[A'_{s'}]\}$ ($F_r = A'_1 * \cdots * A'_{s'} * B'$) be any carrying free factor system for $\{w_1,\dots,w_t\}$, and let $\mathcal{T}'$ be the Bass--Serre tree of the graph of groups with one central vertex of trivial group, $s'$ rays to vertices with stabilizers $A'_1,\dots,A'_{s'}$, and $\rk(B')$ self-loops at the central vertex, all with trivial edge stabilizers~\cite[Section~I.5]{Serre1980}. Every nonidentity $w_\ell$ is conjugate into some $A'_{j}$ and hence acts elliptically on $\mathcal{T}'$. For each terminal component $G_a$ ($1 \le a \le s$), restricting the $\mathcal{T}'$-action to $A_a \cong \pi_1(G_a)$ makes every circuit carried by $G_a$ elliptic; by Lemma~\ref{lem:stop} (when $\rk(G_a) \ge 2$) or the circle observation after Lemma~\ref{lem:stop} (when $\rk(G_a) = 1$), $A_a$ fixes a vertex of $\mathcal{T}'$. Because $A_a \ne \{1\}$ and the central vertex has trivial stabilizer, $A_a$ fixes a translate of one of the $A'_j$-vertices, so $g^{-1} A_a g \subseteq A'_j$ for some $j$ and $g \in F_r$, proving refinement. For mutual refinement, compose the two maps on factors. Each nontrivial source factor is contained in a conjugate of the composite target factor of the same system. Its nontrivial elements already fix its own vertex and cannot fix a second vertex because edge stabilizers are trivial. Hence the target vertex is the original one and its stabilizer is the original factor. Both inclusions in the composite must be equalities, and the two maps are inverse bijections on conjugacy classes.

For each nonidentity input $w_\ell$, the recursion produces its assigned factor index $a(\ell) \in \{1,\dots,s\}$ and an SLP word $z_\ell \in A_{a(\ell)}$ freely homotopic on $R_r$ (hence conjugate in $F_r$) to $w_\ell$. Compute $\red(w_\ell) = \alpha w_0 \opp{\alpha}$ and $\red(z_\ell) = \beta z_0 \opp{\beta}$ ($\alpha = c_\ell$, $w_0 = w_{\ell,0}$) and locate $w_0$ as a substring of $z_0 z_0$ by Proposition~\ref{prop:slp-toolkit}(3),(4), factoring $z_0 = U V$ and $w_0 = V U$. Setting
\begin{equation}\label{eq:conjugator}
g_\ell = \red\bigl(\alpha \, \opp{U} \, \opp{\beta}\bigr)
\end{equation}
yields $g_\ell z_\ell g_\ell^{-1} =_{F_r} (\alpha U^{-1}\beta^{-1})(\beta U V \beta^{-1})(\beta U \alpha^{-1}) =_{F_r} \alpha V U \alpha^{-1} =_{F_r} w_\ell$, so $g_\ell^{-1} w_\ell g_\ell =_{F_r} z_\ell \in A_{a(\ell)}$ (without altering the common ambient basis across $\ell$). This completes Theorem~\ref{thm:many}(1).

For a single nonidentity input $w = w_1$ (Theorem~\ref{thm:main}), there is one circuit, hence $s = 1$ terminal factor $A_1$ of rank $q = q_1 \ge 1$. Conjugate the entire returned ambient basis $(b^0_1,\dots,b^0_r)$ by $g_1$ to obtain $b_i = \red(g_1 b^0_i \opp{g_1})$ ($1 \le i \le r$), so $(b_1,\dots,b_r)$ is a free basis of $F_r$ and $A = g_1 A_1 g_1^{-1} = \langle b_1,\dots,b_q\rangle$ contains $w =_{F_r} g_1 z_1 g_1^{-1}$ literally. If $H$ is any free factor of $F_r$ ($F_r = H * H^c$) with $w \in H$, let $\mathcal{T}_H$ be the Bass--Serre tree of $F_r = H * H^c$ with distinguished vertex $v_H$ of stabilizer $\Stab_{F_r}(v_H) = H$ and trivial edge stabilizers; restricting to $A \le F_r$ and choosing the orbit of $v_H$ with lift $v_H$ as base vertex in $A \backslash \mathcal{T}_H$ exhibits $\Stab_A(v_H) = A \cap H$ as a free factor of $A$ (and hence of $F_r$) containing $w \ne 1$. By refinement, $A$ embeds into a conjugate of $A\cap H$. A free factor contained in a subgroup splits off in that subgroup, by the same tree restriction. Therefore $\rk(A) \le \rk(A \cap H) \le \rk(A)$, forcing the free-factor complement of $A \cap H$ in $A$ to have rank~$0$; hence $A \cap H = A$, i.e., $A \subseteq H$, so $A$ is the unique least based free factor containing $w$. Finally, $w$ is primitive in $F_r$ if and only if $\langle w\rangle$ is a rank-$1$ free factor of $F_r$, which holds if and only if $q = 1$ and $w =_{F_r} b_1^{\pm 1}$ (equivalently, the terminal circle circuit has width~$1$, which we also check directly by comparing $\red(w)$ against $b_1$ and $\opp{b_1}$); when $w =_{F_r} b_1^{\pm 1}$, replacing $b_1$ by $\red(W_{\mathcal{G}}(o_1))$ sets $W_{\mathcal{B}}(b_1) = \red(W_{\mathcal{G}}(o_1))$ literally.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:many}(2) and~(3)]
For~(2), maintain $p \in \{0,\dots,r\}$, an ordered ambient SLP basis $(a_1,\dots,a_r)$ of $F_r$ such that $A = \langle a_1,\dots,a_p\rangle$ is the least based free factor containing the inputs processed so far, and its inverse SLP basis $(\alpha_1,\dots,\alpha_r)$ computed via Proposition~\ref{prop:witness} (starting at $p = 0$, $A = \{1\}$, and $a_i = \alpha_i = x_i$). To process the next original input root $o_\ell$ representing $y = w_\ell$: substitute $x_j \mapsto \alpha_j$ into $o_\ell$, freely reduce in $r$ basis letters by Proposition~\ref{prop:slp-toolkit}(4), and test whether only the first $p$ basis letters appear. If so, $y \in A$ already, and we leave $p$, $(a_1,\dots,a_r)$, and $(\alpha_1,\dots,\alpha_r)$ completely untouched (incurring zero growth of the stored basis across arbitrarily many redundant inputs).

If letters beyond index $p$ occur, then $y \notin A$. Write $F_r = A * A^c$ and let $J = \langle A, y\rangle \le F_r$. Restricting the Bass--Serre tree of $F_r = A * A^c$ to $J$ at the vertex stabilized by $A$ exhibits $J \cap A = A$ as a free factor of $J$, so $J = A * C$ for some free subgroup $C \le J$. Because $y \in J \setminus A$, $C \ne \{1\}$, so $\rk(J) = p + \rk(C) \ge p + 1$; conversely $J = \langle a_1,\dots,a_p,y\rangle$ is $(p+1)$-generated, so $\rk(J) = p + 1$. By the Hopfian property of finitely generated free groups, the surjective homomorphism $F_{p+1} \twoheadrightarrow J \cong F_{p+1}$ mapping the standard generators to $(a_1,\dots,a_p,y)$ is an isomorphism, so $(a_1,\dots,a_p,y)$ is a free basis of $J$. For completeness, a nontrivial reduced word separates from the identity on a finite set by drawing its path through distinct successive vertices. Each generator acts there by a partial injection, since the word is reduced. Extend these to permutations. This proves residual finiteness. If an onto endomorphism had a nontrivial kernel element, take a finite quotient distinguishing it. Two composites of that quotient with different iterates would agree, since the group is finitely generated. Cancel the smaller iterate by surjectivity to contradict separation. Form the single compressed word
\begin{equation}\label{eq:squares}
z = a_1^2 \cdots a_p^2 \, y^2 \in J \setminus \{1\}.
\end{equation}
We claim that no proper free factor of $J$ contains a conjugate of $z$: for $p = 0$, $J = \langle y\rangle \cong \Z$ is freely indecomposable and $z = y^2 \ne 1$; for $p \ge 1$, writing $(u_1,\dots,u_{p+1}) = (a_1,\dots,a_p,y)$, $z = u_1^2 \cdots u_{p+1}^2$ is an immersed circuit on the rose $R_{p+1}$ occupying all $p+1$ petals whose local turn graph on $\{u_1,\opp{u_1},\dots,u_{p+1},\opp{u_{p+1}}\}$ consists of the turns $(\opp{u_i}, u_i)$ and $(\opp{u_i}, u_{i+1})$ (indices modulo $p+1$), which trace the single Hamiltonian cycle
\[
u_1 - \opp{u_1} - u_2 - \opp{u_2} - \cdots - u_{p+1} - \opp{u_{p+1}} - u_1
\]
of length $2(p+1) \ge 4$ (connected and without cut vertices), so Lemma~\ref{lem:stop} rules out every proper free splitting of $J$ carrying $[z]$. Now for any free factor $H$ of $F_r$: if $J \subseteq H$, then $z \in H$; conversely, if $z \in H$, Bass--Serre restriction of $F_r = H * H^c$ to $J$ makes $J \cap H$ a free factor of $J$ containing $z$, whence $J \cap H = J$ and $J \subseteq H$. Thus a free factor of $F_r$ contains $\langle A, y\rangle$ if and only if it contains $z$. Apply Theorem~\ref{thm:main} to $z$ to obtain the updated least based free factor $A_{\mathrm{new}} = \langle a'_1,\dots,a'_{p'}\rangle$ of rank $p'>p$ (indeed $A$ splits off in $A_{\mathrm{new}}$ by tree restriction and $y\notin A$) with ambient completion $(a'_1,\dots,a'_r)$, and compute its inverse SLP basis via Proposition~\ref{prop:witness}. Because $p$ strictly increases in $\{0,\dots,r\}$, at most $r$ updates occur regardless of $t$; composing the polynomial size bound of Theorem~\ref{thm:main} at most $r$ times yields deterministic polynomial bit time in $\|\mathcal{G}\|$.

For~(3), reject immediately if $t > r$, and return $(x_1,\dots,x_r)$ if $t = 0$. For $1 \le t \le r$, compute the least based free factor $A = \langle a_1,\dots,a_p\rangle$ of $\{w_1,\dots,w_t\}$ with complement $(a_{p+1},\dots,a_r)$ by~(2). If $(w_1,\dots,w_t)$ extends to a basis of $F_r$, then $\langle w_1,\dots,w_t\rangle$ is itself a rank-$t$ free factor containing $\{w_1,\dots,w_t\}$, forcing $A = \langle w_1,\dots,w_t\rangle$, $p = t$, and $a_1,\dots,a_t \in \langle w_1,\dots,w_t\rangle$. Conversely, check $p = t$ and run $t \le r$ calls to Proposition~\ref{prop:witness} (with fixed generator count $k = t \le r$) to test whether $a_i \in \langle w_1,\dots,w_t\rangle$ for all $1 \le i \le t$ (this step rejects proper powers such as $(x_1^2)$, where $p = 1 = t$ but $x_1 \notin \langle x_1^2\rangle$). When both tests pass, $\langle w_1,\dots,w_t\rangle = A \cong F_t$, so by the Hopfian property of $F_t$ the $t$-tuple $(w_1,\dots,w_t)$ is an ordered free basis of $A$, and $(\red(W_{\mathcal{G}}(o_1)),\dots,\red(W_{\mathcal{G}}(o_t)), a_{t+1},\dots,a_r)$ is the required ordered SLP basis of $F_r$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:packets}]
Reject immediately if $\sum_{j=1}^d r_j > r$ or if $P_i = \varnothing$ for any $i \in \{1,\dots,m\}$ (note $\sum_{j=1}^d r_j \le r$ with $r_j \ge 1$ forces $d \le r$). For each $i \in \{1,\dots,m\}$, compute the least based free factor $L_i = \langle b_{i,1},\dots,b_{i,k_i}\rangle$ of $H_i$'s generating list by Theorem~\ref{thm:many}(2). Here $k_i = 0 \iff H_i = \{1\}$; for every $i$ with $k_i \ge 1$, form $z_i = b_{i,1}^2 \cdots b_{i,k_i}^2 \ne 1$. As shown in the proof of Theorem~\ref{thm:many}(2), any free factor $F'$ of $F_r$ (such as $g_i F_{(j)} g_i^{-1}$) satisfies $H_i \subseteq F' \iff L_i \subseteq F' \iff z_i \in F'$, i.e., $g_i^{-1} H_i g_i \subseteq F_{(j)} \iff g_i^{-1} z_i g_i \in F_{(j)}$.

If all $H_i$ are trivial ($k_i = 0$), partition $(x_1,\dots,x_r)$ into blocks of sizes $r_1,\dots,r_d, r - \sum r_j$ and set $g_i = 1$, $\sigma(i) = \min P_i$. Otherwise run Theorem~\ref{thm:many}(1) on $\{z_i : k_i \ge 1\}$ to obtain $s \in \{1,\dots,r\}$ terminal factors $A_1,\dots,A_s$ ($\rk(A_a) = q_a \ge 1$) with complement $C$ ($F_r = A_1 * \cdots * A_s * C$), factor assignments $a(i) \in \{1,\dots,s\}$, and conjugators $u_i$ with $u_i^{-1} z_i u_i \in A_{a(i)}$ (whence $u_i^{-1} H_i u_i \subseteq A_{a(i)}$).

Suppose a valid decomposition $F_r = F_{(1)} * \cdots * F_{(d)} * B_{\mathrm{comp}}$ with map $\sigma$ and conjugators $g_i$ exists. Because $\{[F_{(1)}],\dots,[F_{(d)}]\}$ carries every $[z_i]$, refinement in Theorem~\ref{thm:many}(1) supplies a map $\tau \colon \{1,\dots,s\} \to \{1,\dots,d\}$ and elements $w_a \in F_r$ such that $w_a^{-1} A_a w_a \subseteq F_{(\tau(a))}$ for each $1 \le a \le s$. For every nontrivial $H_i$, the nontrivial element $z_i$ has conjugate $(u_i w_{a(i)})^{-1} z_i (u_i w_{a(i)}) \in F_{(\tau(a(i)))}$ and conjugate $g_i^{-1} z_i g_i \in F_{(\sigma(i))}$. In the Bass--Serre tree of $F_r = F_{(1)} * \cdots * F_{(d)} * B_{\mathrm{comp}}$, trivial edge stabilizers imply that $z_i \ne 1$ fixes at most one vertex, forcing those two conjugates to lie in the same factor: $\sigma(i) = \tau(a(i))$. Moreover, applying abelianization $\ab \colon F_r \twoheadrightarrow \Z^r$ (which kills conjugation and maps $F_r = A_1 * \cdots * A_s * C$ to $\bigoplus_{a=1}^s \ab(A_a) \oplus \ab(C)$), the inclusions $w_a^{-1} A_a w_a \subseteq F_{(j)}$ for all $a \in \tau^{-1}(j)$ imply $\bigoplus_{a \in \tau^{-1}(j)} \ab(A_a) \subseteq \ab(F_{(j)})$, whence
\[
\sum_{a \in \tau^{-1}(j)} q_a \le \rk_{\Z}\bigl(\ab(F_{(j)})\bigr) = r_j \qquad (1 \le j \le d).
\]

Conversely, enumerate all $d^s \le r^r = O_r(1)$ maps $\tau \colon \{1,\dots,s\} \to \{1,\dots,d\}$ and check whether some $\tau$ satisfies $\tau(a(i)) \in P_i$ for all nontrivial $H_i$, $\tau(a(i)) = \tau(a(i'))$ for $(i,i') \in E_{\mathrm{same}}$, $\tau(a(i)) \ne \tau(a(i'))$ for $(i,i') \in E_{\mathrm{diff}}$, and $\sum_{a \in \tau^{-1}(j)} q_a \le r_j$ for all $1 \le j \le d$. Since $\sum_{j=1}^d (r_j - \sum_{a \in \tau^{-1}(j)} q_a) \le r - \sum_{a=1}^s q_a = \rk(C)$, any passing $\tau$ yields an immediate solution by grouping $\bigcup_{a \in \tau^{-1}(j)} B_a$ together with $r_j - \sum_{a \in \tau^{-1}(j)} q_a$ unused basis elements from $C$ to form $F_{(j)}$, leaving the remaining basis elements of $C$ in $B_{\mathrm{comp}}$, setting $\sigma(i) = \tau(a(i))$ and $g_i = u_i$ for nontrivial $H_i$ (as $u_i^{-1} H_i u_i \subseteq A_{a(i)} \subseteq F_{(\tau(a(i)))}$), and setting $\sigma(i) = \min P_i$, $g_i = 1$ for trivial $H_i$.
\end{proof}

\section{Verification and reproducibility}\label{sec:checks}

The following examples test conventions on which the proofs depend. They do not establish running times. During development, Python models tested portions of the schedule on explicit words (including relaxed thresholds), folded small graphs with words in the supplied generators, and compared compressed reads to direct reads. No integrated implementation of the complete compressed algorithm is claimed.

\subsection*{Finite computational controls}
Here are checks that can be performed independently.
\begin{enumerate}
\item \emph{Isolated start.} Take the sole transition to be a loop labeled $01$ at state $0$, and test $10$ from isolated state $1$. The answer is the empty trace at $1$. An early program allocated a private state numbered $1$ and incorrectly returned a whole transition. Reserve the start even when isolated.
\item \emph{Exposed units.} Take a single edge with label equal to the test $0120$. After the block step the outer $0$'s are explicit and the interior reads $12$ in the corresponding singleton block alphabet. Put $0,2$ on the left and $1$ on the right. The first two test symbols pair. The interior exposes both letters, the second of which must remain individually readable. The answer is length four with the one original transition as trace.
\item \emph{Compressed cycle and final partial edge.} Use states $9,6$ and transitions $9\to6$ labeled $112$ and $6\to9$ labeled $33$, in that order. For $n=2^{240}+37$ build $(11233)^n1123$ by repeated squaring. Starting at $9$, the longest explicit-state prefix has length $5n+3$, ends at $6$ and has trace $(01)^n0$. This case was checked with the prototype reader using binary lengths and token queries without expanding the trace.
\item \emph{Based support.} In $F(x,y)$, the two elements $x$ and $y x\opp{y}$ have the same conjugacy class. They do not commute, so no cyclic factor contains both literally. The finest carrying system has one cyclic factor while the least based factor has rank two. The one-entry tuple $(x^2)$ has based rank one and fails the membership test for its supporting generator.
\end{enumerate}

\subsection*{Distinction from separate Lean~4 developments}
There is no Lean certificate for the conclusions of this paper in the materials examined. Two separate Lean~4.37.1 projects were consulted only to check their scope. The first treats compressed Whitehead minimization in rank two (compare~\cite[p.~3, Problem~1.4]{Kapovich2026}). The second concerns languages of ordinary reduced words and bases, and primitivity blocking (compare~\cite[Section~5]{CiobanuElderFerov2018} and~\cite[Problem~5.1]{KochHydeEtAl2025}). The private project records credit OpenAI GPT-6.3 Astra for work on both projects and Google Gemini 4 Neon for the rank-two machine and reduction proofs. Neither project supplies the full fixed-rank algorithms proved here.

A complete formalization of the present paper in Lean~4 would require formalizing binary straight-line programs and composition systems over $\Sigma_r$ for arbitrary fixed $r$, deterministic polynomial bit-time string equality and compressed pattern matching, the graph schedule of Sections~\ref{sec:graphs}--\ref{sec:schedule}, the surviving-letter reset of Section~\ref{sec:reset}, trace recompression and global Stallings folding with generator words of Section~\ref{sec:fold}, and multi-stretch free-factor assembly on an explicit binary machine model.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}